\documentclass[12pt]{article}
\usepackage{amsmath,amssymb,amsfonts,mathtools}
\usepackage[letterpaper,top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm}
\usepackage{tikz-cd}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Strictification and Morita Equivalence for Geometric HoTT},
  pdfauthor={Zhenyu Sun}}
\allowdisplaybreaks[1]

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\U}{\mathcal U}
\newcommand{\V}{\mathcal V}
\newcommand{\Spc}{\mathcal S}
\newcommand{\Cat}{\mathsf{Cat}}
\newcommand{\Log}{\mathsf{Log}}
\newcommand{\Raw}{\mathsf{Arr}}
\newcommand{\Str}{\mathsf{Fill}}

\newcommand{\sSet}{\mathbf{sSet}}
\newcommand{\D}{\mathcal D}
\newcommand{\B}{\mathcal B}
\newcommand{\A}{\mathcal A}
\newcommand{\C}{\mathcal C}

\newcommand{\M}{\mathcal M}

\newcommand{\op}{\mathrm{op}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\geo}{\mathrm{geo}}

\newcommand{\oo}{\infty}

\newcommand{\into}{\hookrightarrow}
\newcommand{\hh}[2]{\langle #1,#2\rangle}

\newcommand{\tri}{\triangleright}
\newcommand{\hsh}[1]{\mathsf h(#1)}

\newcommand{\bo}{\boxtimes}

\newcommand{\cell}[1]{\mathsf{#1}}

\newcommand{\pr}{\mathrm{pr}}
\DeclareMathOperator{\Map}{Map}
\DeclareMathOperator{\Fun}{Fun}
\DeclareMathOperator{\Mod}{Mod}

\DeclareMathOperator{\Ind}{Ind}

\DeclareMathOperator{\Syn}{Syn}
\DeclareMathOperator{\Sec}{Sec}
\DeclareMathOperator{\Tm}{Tm}
\DeclareMathOperator{\Ty}{Ty}

\DeclareMathOperator*{\colim}{colim}
\newcommand{\W}{\mathcal W}
\newcommand{\Spl}{\mathsf{Split}_{\Delta}}
\newcommand{\T}{\mathcal T}
\newcommand{\Y}{\mathcal Y}
\newcommand{\PP}{\mathcal P}
\newcommand{\dd}{\dot U}
\newcommand{\ctxs}{\mathsf C}
\newcommand{\HC}{\mathsf{HC}}
\newcommand{\dep}{\mathsf{ind}}
\newcommand{\core}{^{\simeq}}

\newcommand{\sem}{\mathsf{L}}
\newcommand{\hc}{\mathrm{hc}}
\newcommand{\Delt}[1]{\Delta[#1]}

\title{Strictification and Morita Equivalence for~Geometric~HoTT}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Two implementations of colimit induction can return different
sections on corresponding inputs. Consider two diagrams of split
models of geometric homotopy type theory indexed by any ordinary
category in a fixed universe. We prove that a prescribed equivalence
of their context diagrams lifts, up to homotopy relative to the
endpoints, to a span of strict weak equivalences. A single
eliminator in the middle model projects to both chosen sections
and computes on the entire weighted cocone with the prescribed
boundary. We obtain a levelwise equivalence of classification
diagrams and a simultaneous strict realization of the simplicial
diagram of powers of each logos. Split models and strict algebras of marked
arrays both present the category of logoi and geometric functors.
Two arrays have naturally equivalent categories of models on all
logoi precisely when there is a strict weak equivalence between
their free algebras.
\end{abstract}

\setcounter{tocdepth}{1}
\hypersetup{bookmarksdepth=2}
\tableofcontents
\newpage

\section{Which computations must a comparison preserve?}

In a pushout $B\amalg_A C$, a section of a family is determined,
up to coherent equivalence, by sections on $B$ and $C$ and a path
between their restrictions to $A$. Even when $A=B=C=*$ and both
maps are identities, the path matters. For the constant family with
fiber $S^1$, fix the value $1$ on each outer point. The remaining
datum is a loop in $S^1$ based at $1$. Its winding number can be
any integer.

Now choose two implementations of pushout induction. Their pushout
types may differ, and so may the sections they return on corresponding
inputs. An equivalence of context categories gives no equality
between these choices. We seek a third model with a strict map to
each of the two given models. Its eliminator must project to the two
chosen sections and must compute on the entire path. In a diagram
of models, the choice must also commute with every transition.

\subsection{Logoi and strict models}

Fix Grothendieck universes $\U=V_\kappa\in\V\in\W$ with strongly
inaccessible bounds. Small means $\U$-small. We take $\W$-small
presentations of essentially $\V$-small $\infty$-categories and
work in a further universe for collections of models. Write $\Log$
for the $\oo$-category of such $\infty$-categories $E$ with finite
limits and small colimits satisfying descent. Thus for each small
simplicial set $K$ and diagram $D:K\to E$, restriction induces an
equivalence
\begin{equation}\label{vk}
 E_{/\colim D}\ \longrightarrow\
       \lim_{k\in K^\op} E_{/D(k)} .
\end{equation}
An arrow in $\Log$ is a geometric functor, preserving finite limits
and small colimits. This is the inverse-image direction. Mapping
spaces retain all natural equivalences. We recover noninvertible
transformations in Section~\ref{last}.

A split model has contexts, types and terms with strictly functorial
substitution. It has chosen homotopy colimits of external coherent
diagrams, dependent extension with a prescribed boundary, and
gluing. One may also include unit types, dependent sums and
intensional identity types together with their eliminators. Whether
to include this group of operations and whether to require dependent
extension for gluing are two independent choices, each fixed
throughout. Descent is a condition on the category of contexts.
A type obtained by gluing a cartesian family need only restrict to
an equivalent family.

The models and their strict maps are defined on external simplex
parameters in every degree. A weak equivalence is detected on the
$\infty$-category of contexts in degree zero. Denote the resulting
relative category by $(\Spl,W)$. Write $(\Str,W_{\rm a})$ for the
strict algebras on $\V$-small arrays in the marked-array calculus
of \cite{II}. Their weak equivalences are again detected on
context categories.
\begin{theorem}[Global comparison]\label{main}
For every $\V$-small ordinary category $I$, passage to contexts induces an
equivalence of spaces
\begin{equation}\label{strong}
 \big|N\,w(\Spl^I)\big|\ \longrightarrow\ \Fun(NI,\Log)\core .
\end{equation}
The source is the classifying space of strict diagrams and
pointwise weak equivalences. The target is the core of the functor category. There are equivalences of $\infty$-categories
\begin{equation}\label{comparison}
 \Spl[W^{-1}]\ \xrightarrow{\ \sim\ }\ \Log\
             \xleftarrow{\ \sim\ }\ \Str[W_{\rm a}^{-1}].
\end{equation}
For either presentation, localization of strict $I$-diagrams at
pointwise weak equivalences gives $\Fun(NI,\Log)$.

Formula \eqref{strong} also holds for strict algebras in place of
split models.
\end{theorem}

The single-model construction in \cite[Theorem~8.4]{II} accepts
coherent prisms. Here the input to gluing is a strict enriched
transformation. Section~\ref{realize} explains when a coherent
arrow can be represented in this form by changing its source.
We compare the operations of Section~\ref{spec} throughout.

A diagram poses two further problems. First we must choose the
operations simultaneously. If two arrows lead from $i$ to $j$,
they need not carry a context to the same object. We keep a copy
of the probes at $j$ for each arrow from $i$. A transition acts
by precomposition on these labels. One choice of operation on the
total category of probes then suffices at every vertex.

Second, a diagram may already carry its choices. Given two such
diagrams, we realize a specified equivalence between them by a span
of strict maps. Section~\ref{relation} constructs the contexts and
types of the middle model. In Section~\ref{compute} both prescribed
sections enter the lower edge of one lifting square. Its diagonal
is the required eliminator. Realization and comparison together
control every homotopy group of \eqref{strong}, by applying the same
two constructions to products of $I$ with finite face posets.
Section~\ref{array} proves the assertion for strict algebras by
a separate argument using relative initiality.

\subsection{Scope and related results}

Maruyama \cite[Corollaries~46--47]{Mar} compares coherent
interpretations of geometric theories with geometric functors
between Grothendieck classifiers. Here we allow logoi without a
presentability assumption relative to $\U$. Petrowitsch
\cite[Theorem~5.30 and Remark~5.36]{Pet} proves an internal
language theorem for elementary $\infty$-toposes with a hierarchy
of universes and explains the additional coherence problem raised
by pushouts. Our fragment has external colimit shapes and includes
neither a chosen hierarchy of univalent universes nor recursive
higher inductive types.

For elementary $\oo$-toposes with enough universes, Maruyama
\cite[Theorems~2.4 and 3.1]{Lang} proves a localization theorem
and realizes ordinary diagrams relative to a full sieve. His
formulas (5) and (6) give a comparison by four weak equivalences
and the relative Yoneda construction used below. In the geometric
fragment one needs an envelope in which the probes preserve small
colimits. We localize separately over each vertex and use the
slices of this localization to compare the two chosen eliminators
in a single span. This gives the fixed-end calculation even for
a diagram with automorphisms.

The proof draws on local universes \cite{LW,LS} and on the use of
simplicial presheaves by Kapulkin and Szumi{\l}o \cite{KS} to
compare models of finite-limit type theory. For the comparison here
a judgment must be evaluable on a simplex of a mapping space.
This explains why the strict maps in Definition~\ref{def:model}
act in every parameter degree.

Nguyen and Uemura prove a localization theorem for the finite-limit
fragment \cite[Theorem~6.2]{NU}. Uemura uses modalities and oplax
limits to recover diagrams indexed by mode sketches
\cite[Theorem~6.4]{Uem}. Here the transitions are geometric functors.
The comparison must respect operations already specified at both
ends of a diagram. Proposition~\ref{span} constructs the two strict
projections simultaneously.

\section{A parameter convention for split models}\label{spec}

\subsection{Contexts and substitution}

An ordinary split category with families has a terminal context,
sets of types $A$ over $x$, terms of each $A$, and strictly functorial
substitution. Its chosen context $x.A$ represents pairs
$(u:z\to x,a\in\Tm_z(A[u]))$, by a specified projection and generic
term. This includes the pairing equations.

Take a strict functor $M_\bullet:\Delta^\op\to\mathsf{CwF}$ into
split categories with families and strict maps. Write $\theta^*$
for restriction and $c_k$ for the constant restriction of a
degree-zero context $c$ to degree $k$. A parameter substitution
$(z,k)\to(x,n)$ consists of $\theta:[k]\to[n]$ and an arrow
$u:z\to\theta^*x$ in $M_k$. We write $M_k(v,w)$ for the set of
context maps in that degree.

Fix $x,y$ in degree $n$. An $m$-simplex of $[x,y]_n$ assigns an arrow
\[
 f_{\theta,\alpha}:\theta^*x\longrightarrow\theta^*y
 \quad\text{to each }\quad
 (\theta,\alpha):[k]\longrightarrow[n]\times[m]
\]
with $\gamma^*f_{\theta,\alpha}=f_{\theta\gamma,\alpha\gamma}$
for every $\gamma:[l]\to[k]$. The first index restricts the
contexts and the second parametrizes a map between them.
Composition is componentwise. This gives a simplicial category
in each degree and likewise in each slice.
At $m=0$ evaluation at $\theta=\id$ recovers the ordinary arrows.
At $n=0$ we obtain the simplicial category $\ctxs(M)$, with
$\ctxs(M)(c,d)_k=M_k(c_k,d_k)$.

Write $\Delt n$ for the standard simplex. For a degree-zero source
$c$ and a context $x$ of degree $n$ form
\begin{equation}\label{frame}
 h_c(x)_k=\coprod_{\theta:[k]\to[n]} M_k(c_k,\theta^*x)
       \longrightarrow (\Delt n)_k,\qquad (\theta,r)\longmapsto\theta .
\end{equation}
We require $h_c(x)\to\Delt n$ and, for every display $x.A\to x$,
$h_c(x.A)\to h_c(x)$ to be Kan fibrations. In degree zero this makes
$\ctxs(M)$ locally Kan. Comprehension gives pullbacks along
displays which are strict on the tests and therefore homotopy
pullbacks in the degree-zero context category. The same conclusion
holds after restriction to any vertex. We impose no fibration
test on maps from an arbitrary nonconstant source of degree $n$.
The chosen terminal context is enriched terminal in degree zero.

We spell out substitution on maps of displays. For $f:x.A\to x.B$
over $x$ and $u:z\to x$, write $q_A(u):z.A[u]\to x.A$ for the
map given by pairing $u\pi$ with the generic term. The map $f[u]$
is uniquely determined over $z$ by
\[
       q_B(u)f[u]=f q_A(u).
\]
The pairing equations give $q_A(uv)=q_A(u)q_{A[u]}(v)$ and hence
$(f[u])[v]=f[uv]$. For a parameter substitution $(\theta,u)$ and an
$m$-simplex $f$, the component at $(\beta,\alpha)$ is
$f_{\theta\beta,\alpha}[\beta^*u]$. This formula preserves
composition, identities and all simplex operators. It also defines
substitution on a telescope of displays, by successive applications
of $q$. We always use the induced substitutions on such diagrams,
cocones and sections.

\subsection{Cocones and computation rules}

For a small simplicial set $K$ let $\A_K=\mathfrak C[K]$ be its
coherent realization. Write $*$ for the new vertex of $K^\tri$
and set $W_K(a)=\mathfrak C[K^\tri](a,*)$. Precomposition makes
$W_K$ a right $\A_K$-module. A diagram at $(x,n)$ is an enriched
functor $D$ from $\A_K$ to displays over $x$, with a named type
at each vertex. Write $D_a$ for its total contexts. A constructor
with value $L=x.\HC(D)$ is a weighted cocone
\[
 j_D:W_K\longrightarrow [D_-,L]_{n,/x}.
\]
In a tensored presheaf category we may regard it as a map from
$H_D=W_K\star D$. The module formula makes sense in the model
even when this tensor does not exist there.

Given a motive $C$ over $L$, put
\[
 \begin{aligned}
 S(C)&=[L,L.C]_{n,/L},\\
 T(C)&=\operatorname{fib}_{j_D}\big(
  \operatorname{Nat}(W_K,[D_-,L.C]_{n,/x})\longrightarrow
  \operatorname{Nat}(W_K,[D_-,L]_{n,/x})\big).
 \end{aligned}
\]
Here $\operatorname{Nat}$ is the simplicial set of enriched module
maps, and the fiber is strict. When $n=0$ it computes the homotopy
fiber. Indeed, the display test for $L.C\to L$ with source $D_a$
gives a Kan fibration, also over $x$ by pullback. Mapping out of
$W_K$ preserves these objectwise fibrations because the weight is
projectively cofibrant, as recalled in Section~\ref{stable}.
This argument uses only constant test sources. Composition with $j_D$ gives
$\rho:S(C)\to T(C)$. Here $L$ in the slice over itself denotes $\id_L$. For a single
constructor $h:H\to L$ over $x$, replace $T(C)$ by
\[
 \operatorname{fib}_h\big([H,L.C]_{n,/x}\longrightarrow[H,L]_{n,/x}\big).
\]

For $m\ge0$, a dependent extension chooses a diagonal in each square
\begin{equation}\label{lifting}
\begin{tikzcd}[column sep=huge]
 \partial\Delt m\arrow[r,"s_\partial"]\arrow[d,hook]&
       S(C)\arrow[d,"\rho"]\\
 \Delt m\arrow[r,"t"']\arrow[ur,dashed,"{\dep(t,s_\partial)}" description]&T(C).
\end{tikzcd}
\end{equation}
Thus at $m=0$ the section $\dep(t)$ computes on the whole cocone.
At $m=1$ the endpoints of the section are also prescribed.
We require strict stability under every parameter substitution,
keeping $m$ fixed. Apart from this stability and the two triangles
there are no equations relating the chosen solutions.

We impose the following rules, including strict stability of
formation and introduction.
\begin{enumerate}
\item Choose $\HC(D)$ and $j_D$ for every diagram and supply
\eqref{lifting} for every motive and $m\ge0$.
\item For a strict enriched transformation $Y\to D$ choose a type
$G$ over $L_D=x.\HC(D)$ and a cocone $Y\to L_D.G$ over the
composite $Y\to D\to L_D$. This operation is defined for all
transformations, so it is available even when cartesianness first
holds after substitution. One may also require \eqref{lifting}
for this total cocone.
\item When the finite constructors are included, choose arrows over $x$
\[
 x\to x.1,\qquad x.A.B\to x.\Sigma_A B,\qquad
 x.A\longrightarrow x.A.A[\pi].\mathsf{Id}_A
\]
and the corresponding dependent extensions. Here $A$ is over $x$,
$B$ over $x.A$, and $\pi:x.A\to x$ is the projection. The last
constructor lies over the diagonal. Sums use the eliminator
presentation.
\end{enumerate}
In degree zero the first two cocones must exhibit the colimits of
$D$ and $Y$ in the derived slice over $x$. The finite constructors
must be equivalences on total contexts. In higher degrees impose
these conditions at every vertex. For a cartesian transformation,
descent at each such vertex identifies $Y$ with the restriction of $G$ up to
equivalence \cite[Lemma~2.1]{I}.

\subsection{The functor on contexts}

\begin{definition}\label{def:model}
An object of $\Spl$ is the preceding $\W$-small structure, subject to
the following conditions on $E_M=N_\hc\ctxs(M)$.
\begin{enumerate}
\item $E_M$ belongs to $\Log$.
\item Every arrow into a context is equivalent over it to a display.
\end{enumerate}
An arrow is a natural transformation of simplicial objects in
$\mathsf{CwF}$ preserving the listed data on the nose in every
parameter degree. Weak equivalences
are the arrows inducing equivalences of $E_M$.
\end{definition}

At degree zero the display category over $x$, with all enriched maps over $x$,
presents $(E_M)_{/x}$. Indeed the strict mapping fiber computes
the homotopy fiber by \eqref{frame}. More explicitly, for displays
$d:D\to x$ and $e:B\to x$ one takes the fiber at $d$ of
$\ctxs(M)(D,B)\to\ctxs(M)(D,x)$. The projections give an enriched transformation from the
total-object functor to the constant functor at $x$. Its nerve
defines a functor to the fiber of target evaluation on
$\Fun(\Delt1,E_M)$ at $x$, a model of the slice. The calculation
just given proves full faithfulness. Coverage gives essential surjectivity.
A strict map preserves pullbacks along displays, hence
all derived pullbacks by coverage. It preserves the terminal context. It preserves small colimits by
the rule over the terminal context and the equivalence of the display
category there with $E_M$. In fact one can transport a small
diagram across a quasi-inverse of this equivalence and then use
coherent realization to obtain a diagram of displays of the required
shape. Thus $M\mapsto E_M$ gives $\sem:N\Spl\to\Log$,
with weak equivalences detected by $\sem$. This also proves that equivalence on
contexts implies equivalence on the derived family categories and
section spaces over degree-zero contexts. Distinct names for the same display
need not be identified.

\begin{remark}\label{names}
In a simplicial presheaf model one may use families over the elements
of $\Delt n$ to present objects over $\Delt n$. Pulling back such a
family is literal precomposition. A display over it is a further
family, and comprehension takes ordered pairs in each fiber.
This presents the usual split realizations by local universes with
simplex parameters. The external mapping sets above coincide with
the simplicial maps in the slice, by decomposing
$\Delt n\times\Delt m$ into its simplices. In the proof we always use
this convention, including for reindexing along functors of probes.
\end{remark}

\section{A test for a global comparison}\label{test}

To compare two classification diagrams it suffices to realize
objects and prescribed paths for a suitable class of diagram
shapes. Products with finite posets will supply the higher spheres.
The path prescription lets us keep track of their basepoints.

\begin{lemma}\label{finite}
Let $\D$ be an ordinary relative category and $L:N\D\to\C$ a
functor such that a map of $\D$ is a weak equivalence precisely
when its image in $\C$ is an equivalence. Assume the following
for every finite poset $I$.
\begin{enumerate}
\item Every diagram $NI\to\C$ is equivalent to the image of a strict
diagram in $\D$.
\item Given strict diagrams $A,B$ and an equivalence
$\alpha:LA\simeq LB$ in $\Fun(NI,\C)$, there is a zigzag of
pointwise weak equivalences between $A$ and $B$ whose image represents
the path class of $\alpha$ relative to its endpoints.
\end{enumerate}
Then $|Nw(\D^I)|\to\Fun(NI,\C)\core$ is an equivalence for every
such $I$. The localization of $\D^I$ at pointwise weak equivalences
is $\Fun(NI,\C)$.
\end{lemma}
\begin{proof}
Write $Y=Nw(\D^I)$ and $X=\Fun(NI,\C)\core$, with $X$ Kan.
For a finite poset $J$, a map $NJ\to X$ amounts to a diagram on
$J\times I$ carrying the $J$-arrows to equivalences. Realize this
diagram by the first hypothesis. Detection makes the strict
representative a map $NJ\to Y$. The comparison to the given
diagram is a homotopy in $X$, since all its $J$-arrows and
comparison components are equivalences in $\Fun(NI,\C)$.

Conversely, if two maps $NJ\to Y$ have homotopic images, apply
the second hypothesis on $J\times I$. Every intermediate diagram
still sends $J$-arrows to weak equivalences by two out of three.
Thus each step gives a homotopy $NJ\times\Delt1\to Y$ in one
direction. At $J=*$ this proves bijectivity on components. The
second hypothesis for $I$ also lifts every path class between
the images of two specified vertices of $Y$.

Fix a vertex $y\in Y$. For $q\ge1$ take as a based $q$-sphere
the nerve $K$ of the face poset of the boundary of a
$(q+1)$-simplex, omitting the empty face. A based map to $X$ lifts
up to free homotopy. The basepoint traces a path from the image
of the lifted basepoint to the image of $y$. Lift that path class
with these fixed ends and change basepoint along the lift. This
proves surjectivity on $\pi_q$, including the conjugation for $q=1$.

A class in the kernel has a representative $K\to\operatorname{Ex}^rY$
for some finite $r$, since $K$ is finite and $\operatorname{Ex}^\infty Y$
is a Kan replacement. Its image in $\operatorname{Ex}^r X$ is
null, since $\operatorname{Ex}^r X\to\operatorname{Ex}^\infty X$
is a weak equivalence between Kan complexes. Hence the adjoint
$\operatorname{Sd}^r K\to Y$ has freely null image in $X$ by
the derived subdivision adjunction. Each subdivision is again the
nerve of a finite poset. Comparison with a constant diagram gives
a zigzag of free homotopies to a constant in $Y$. To transpose
each homotopy, precompose with
\[
 \operatorname{Sd}^r(K\times\Delt1)\longrightarrow
     \operatorname{Sd}^r K\times\Delt1
\]
given by the subdivided projections and the iterated last vertex
map on the second factor. At either end this restricts to the
identity of $\operatorname{Sd}^r K$. Our class is therefore
freely null, hence zero at its basepoint.

Apply the result to $I\times[m]$ for every $m$.
The canonical maps form a level equivalence from the Rezk
classification diagram to the complete Segal space of
$\Fun(NI,\C)$. Indeed the $m$-th source space is the groupoid
completion of the category of weak natural transformations of
strict $[m]$-diagrams in $\D^I$. Naturality in $[m]$ comes from
$L$ itself, so none of the choices of lifts in the proof need be
functorial in $I$ or $[m]$. The universal property of the Rezk nerve
\cite[Theorem 3.8]{MG} proves the localization assertion.
\end{proof}

We will use this test with an extra index. For an ordinary category
$I$, suppose the two hypotheses hold for $I\times J$ for every
finite poset $J$. Apply Lemma~\ref{finite} to $\D^I$ and
$\Fun(NI,\C)$ at the one-point poset. Currying identifies the two
hypotheses, including the path classes, since $N(I\times J)=NI\times NJ$
and equivalences of diagrams are pointwise. This proves both
conclusions for $I$ itself.

\section{Presheaves on a diagram of probes}\label{ambient}

The usual Yoneda embedding preserves limits. To make it preserve
small colimits as well, we first localize the presheaves on each
logos. We then assemble these localizations so that a transition
acts by reindexing a family of tests.

\subsection{The ambient envelope}

\begin{lemma}\label{envel}
For $E\in\Log$, in $\PP(E)=\Fun(E^\op,\Spc_\W)$ the presheaves
taking small colimits to limits form an accessible left exact
localization $\Y(E)$. The Yoneda functor with this codomain is fully
faithful and geometric. A geometric $f:E\to E'$ induces a restriction
$f^*:\Y(E')\to\Y(E)$.
\end{lemma}
\begin{proof}
We use the argument of \cite[Lemma~8.1]{II}, keeping $\U$ fixed
and taking $\W$ as the outer universe. In $\PP(E)$ write $P_sE$
for the closure of representables under small colimits. Colimit
evaluation $e:P_sE\to E$ is left adjoint to Yoneda into $P_sE$,
as one checks on representables and then by taking colimits in
the first variable. By relative exactness
\cite[Proposition~2.4]{III}, $P_sE$ is closed under finite limits
in $\PP(E)$ and $e$ is left exact, being the extension of $\id_E$.
Equivalently, descent in $E$ is precisely the test for exactness
of this evaluation \cite[Proposition~7.1]{III}.

Let $S$ consist of the comparisons $\colim yD\to y(\colim D)$ for
small diagrams. These form a $\W$-small set. In the accessible
left exact localization generated by $S$, locality is tested on
pullbacks of the iterated diagonals of maps of $S$, including
order zero, along maps from representables
\cite[Lemma~4.3.2 and Theorem~4.3.3]{ABFJ}.
All these tests belong to $P_sE$ and $e$ inverts them. By adjunction
each representable is local. The sources and targets of the tests
are $\kappa$-compact in $\PP(E)$, since representables are and
$\kappa$-small colimits preserve this property. Hence the local
objects contain $\Ind_\kappa^\W(E)$.

Conversely $S$-locality alone means that a presheaf takes small
colimits to limits. Such presheaves belong to $\Ind_\kappa^\W(E)$
by \cite[Corollary~5.3.5.4]{HTT}. This identifies the localization.
Yoneda preserves finite limits, and the reflector inverts $S$,
which proves the assertion on colimits. Restriction along $f$
preserves the stated condition by preservation of small colimits.
\end{proof}

\subsection{One category of probes}

Fix a $\V$-small ordinary category $I$ and a diagram $NI\to\Log$. Choose a strict
diagram $C:I\to\mathsf{sCat}$ of $\W$-small locally Kan simplicial
categories presenting it. Indeed the projective diagram category
in the Bergner model structure presents the functor category
\cite[Proposition~1.3.4.25]{HA}. The coherent nerve identifies
the underlying category of the Bergner model structure with the
category of $\infty$-categories \cite[Theorem~2.2.5.1]{HTT}.
Choose a projectively cofibrant and fibrant representative. Write $E_i=N_\hc C_i$ and $F_\sigma$ for
the transitions, both before and after taking coherent nerves.

We will also start with two strict diagrams $C^0,C^1$ of locally
Kan simplicial categories and a prescribed equivalence of the
underlying diagrams of logoi. We may then choose
\begin{equation}\label{common}
 C^0\xleftarrow{\ u^0\ } C\xrightarrow{\ u^1\ } C^1
\end{equation}
to represent its path class. Take $u^0$ to be a projective trivial
fibration from a cofibrant replacement. Represent the composite
of $u^0$ and the prescribed equivalence by an actual map $u^1$
to the projectively fibrant $C^1$. Both legs are pointwise
Dwyer--Kan (DK) equivalences, that is, equivalences on homotopy
categories and weak equivalences on mapping spaces.

Passing to categories leaves the space of equivalences of the two
diagrams unchanged. Indeed $\Log$ retains a union of components of
each mapping space. All component equivalences are geometric.
Every mixed edge of a comparison is homotopic to a composite of
such an equivalence and a geometric arrow, so it too is geometric.
The same edge test applies in every higher simplex. In particular
the transitions of the chosen $C$ induce geometric functors.

Let $\T$ be the simplicial Grothendieck construction of the
fiberwise opposites. Thus
\begin{equation}\label{transport}
 \T((i,c),(j,d))=\coprod_{\sigma:i\to j} C_j(d,F_\sigma c).
\end{equation}
Composition sends $(\sigma,a),(\tau,b)$ to
$(\tau\sigma,F_\tau(a)b)$. Put $\M=\sSet^\T$, with covariant
enriched functors. Write $\ell_i(j,d)=I(i,j)$ for the discrete
object with action by postcomposition. A family over $\ell_i$
is a functor on its category of elements $\T_i$. Explicitly its
probes are $(j,\sigma:i\to j,d)$, and an arrow to $(h,\rho,e)$
is a pair $(\tau,b)$ as in \eqref{transport} with $\tau\sigma=\rho$.
Thus $\T_i$ is the same construction over $i/I$ and
\[
       \M_i=\sSet^{\T_i}\cong\M_{/\ell_i}.
\]
Write $\Sigma_i$ for passage to the total object and $X|_{\T_i}$
for the family with value $X(j,d)$ at every $(j,\sigma,d)$.
For $\sigma:i\to j$ let $\sigma^*:\M_i\to\M_j$ reindex along
$\ell_j\to\ell_i$. At $(h,\tau,d)$ this reads the value at
$(h,\tau\sigma,d)$. Consequently $\tau^*\sigma^*=(\tau\sigma)^*$
on families, even when precomposition identifies distinct arrows.

We use $\W$-small simplicial sets. As ordinary categories these are presheaf
categories. Explicitly the elements have sorts $(t,n)$, with
restriction along simplex operators and action by each $n$-simplex
of a hom, subject to composition and restriction. In particular
they are locally cartesian closed, and tensors are products with
constant simplicial sets.

Use the injective model structure \cite[Proposition~A.3.3.2]{HTT}.
Cofibrations are monomorphisms and weak equivalences are objectwise.
It is simplicial, combinatorial and left proper. We localize so
that restriction to each fiber $C_j^\op$ over the identity of $j$ belongs, after derivation,
to $\Y(E_j)$. For this use the derived left Kan extensions of the
comparisons in the proof of Lemma~\ref{envel} from each fiber.
They form a $\W$-small set. Represent them by cofibrations and
apply \cite[Propositions~A.3.7.3 and A.3.7.8]{HTT}. We use
\emph{local} for weak equivalences and fibrations in the resulting
left Bousfield localization. We do the same on every $\T_i$.

\begin{lemma}\label{vertex}
Local equivalences are detected fiber by fiber after applying the
respective reflectors. The derived localization is left exact and
colimits in it are universal. The functors $\Sigma_i$ create
local equivalences and local fibrations. Restriction to $\T_i$
and reindexing along any $\sigma$ preserve both classes.
\end{lemma}
\begin{proof}
The underlying categories of presheaves are the corresponding
$\infty$-functor categories by enriched rectification
\cite[Proposition~4.2.4.4 and Remark~4.2.4.5]{HTT}. Formula \eqref{transport} presents
the cocartesian construction of the diagram of opposites \cite[arXiv version, Theorem~3.3.1]{BW}.
Write $r_j$ for evaluation on the fiber $C_j^\op$. Its derived
right adjoint $s_j$ satisfies
\[
                r_i s_jY\simeq\prod_{\sigma:i\to j}F_\sigma^*Y .
\]
Indeed restricting $\T((i,c),-)$ to $C_j^\op$ gives the coproduct
of representables in \eqref{transport}. Apply the derived
adjunction and Yoneda. The formula is natural in $c$ and includes
the empty product. Lemma~\ref{envel} and closure under products
show that $s_j$ takes local objects to local objects.
Let $a$ be the global reflector, which exists by localization at
the indicated set. For every local $Y$ at $j$, mapping
$r_jX\to r_j aX$ into $Y$ gives an equivalence by adjunction with
$s_jY$. Since $r_j aX$ is local, this proves
$r_j a\simeq a_j r_j$ for the fiber reflector $a_j$. It proves
both detection and left exactness, as the restrictions are jointly
conservative and preserve limits. Colimits in the localization are
therefore computed by taking the reflected colimit in each fiber.
They are universal since they are so in every $\Y(E_j)$.

Apply the same argument over $i/I$. After restriction to the
identity fiber at $j$, a total map is the coproduct of the maps
over $\sigma:i\to j$. The reflector $a_j$ carries it to their
coproduct in $\Y(E_j)$. This coproduct is an equivalence precisely
when every summand map is one. Indeed pulling back along a target
summand recovers its map by universality and disjointness of
coproducts in the left exact localization $\Y(E_j)$.

Hence the localized injective structure on $\M_i$ has exactly
the weak equivalences and monomorphisms of the slice of the
localized model structure on $\M$. The fibrations agree as well,
by lifting. This proves the assertion about $\Sigma_i$ without
assuming that $\ell_i$ is local or fibrant. Reindexing preserves
weak equivalences by the separate fiber tests, and it preserves
fibrations as a right Quillen functor. Its left adjoint,
postcomposition on slices, preserves cofibrations and trivial
cofibrations since it does not change the total map. This applies
also to restriction from $\M$ along $\ell_i\to *$ and to the
unlocalized injective structures.
\end{proof}

As in the general theory of localization \cite[Chapter~4]{Hir},
the cofibrations are unchanged. A local fibration is injective,
hence objectwise a Kan fibration.
For $c\in C_i$ set
\begin{equation}\label{yon}
 y_i(c)(j,\sigma,d)=C_j(d,F_\sigma c).
\end{equation}
This is relative Yoneda as in \cite[(6)]{Lang}. It is represented
by $(i,\id_i,c)$ in $\T_i$, is objectwise Kan and is derived local.
Its derived mapping
space into a local fibrant $X$ is $X(i,\id_i,c)$. Thus after injective
replacement these functors identify $E_i$ fully faithfully with a full
subcategory of the localized category by Yoneda. They preserve
finite limits and small colimits by Lemmas~\ref{envel} and
\ref{vertex}, and commute with restriction since
$\sigma^* y_i(c)=y_j(F_\sigma c)$. In particular their images are
closed under these operations, including the terminal object.

\subsection{A resolution preserving pullbacks}

An objectwise Kan presheaf need not be injectively fibrant. The
following change of presentation makes strict maps into the two
ends of a relation compute derived maps.

\begin{lemma}\label{res}
There is a simplicial, limit-preserving functor $R$ on $\M$,
compatible with restriction and reindexing, and a natural map
$X\to RX$ which is an objectwise equivalence for objectwise Kan $X$.
The functor takes objectwise fibrations to injective fibrations.
\end{lemma}
\begin{proof}
Let $Q$ be the two-sided simplicial bar resolution with $r$-th term
\[
 \coprod_{t_0,\ldots,t_r}\T(t_r,-)\times
 \T(t_{r-1},t_r)\times\cdots\times\T(t_0,t_1)\times X(t_0).
\]
Take its realization. The augmentation is an objectwise equivalence.
At an evaluation object $t$, the extra degeneracy appends $t$
to the string and puts $\id_t$ in its last slot.
For a monomorphism $X\to Y$, the relative latching inclusions are
coproducts of representables times monomorphisms. The degeneracies
insert identities, so their union is a subcomplex and intersects the
term for $X$ in exactly its degenerate part. The skeletal filtration
of realization therefore gives a projective cofibration. Naturality
of the augmentation and two out of three show that $Q$ preserves
objectwise weak equivalences. Thus $Q$ is left Quillen from the
injective to the projective structure. It is simplicial and
cocontinuous, with right adjoint
\[
            RX(t)=\Map_{\M}(Q\T(t,-),X).
\]
The assertion on fibrations follows. The augmented resolution of
a representable is a weak equivalence between projectively cofibrant
objects, proving the assertion on $X\to RX$. 
The formula for $R$ uses only strings beginning at the evaluation
object $t$. Fix a label there. Every such string lifts uniquely
to $\T_i$ from that label, since the successive labels are forced
by postcomposition. Thus in computing $R$ on $\M_i$ we can index
the compatible families by the underlying strings in $\T$,
reading the value of the input at the forced terminal label.
Here one ranges over all terminal labels together. In the monoid
$\{1,e\}$ with $e^2=e$, the arrows $1$ and $e$ out of the label
$e$ have the same terminal label. Their strings remain distinct
since each records its transport arrows.
Faces, degeneracies and action by precomposition use composition
and identities in $\T$. The lifting rule respects all of them.
It follows that reindexing commutes literally with $R$ in these
coordinates, since it changes only the starting label. The same
argument applies to the augmentation and to external simplex
parameters.
\end{proof}

Let $\eta_X:X\to RX$ be the coaugmentation induced by the bar
augmentation. For $X\to P$ put $R_PX=P\times_{RP}RX$, using
$\eta_P$ on the base. In particular set
\begin{equation}\label{Rn}
 R_nX=\Delt n\times_{R\Delt n}RX .
\end{equation}
These functors preserve limits in their slices. For every $g:P'\to P$
the identifications
\[
 R_{P'}g^*X\cong P'\times_{RP'}(RP'\times_{RP}RX)
                  \cong g^*R_PX
\]
commute with the coaugmentations and compose by the pullback identities. The
simplicial structure supplies $B\times RX\to R(B\times X)$ for
any external simplicial set $B$. Since $R$ preserves products,
this map is $(\eta_B,\id)$ in product coordinates. This gives
enriched functors in the slices and makes the displayed
identifications enriched natural. Only limits and this strength will be used.

\begin{lemma}\label{relres}
For an objectwise fibration $X\to P$, the map $R_PX\to P$ is an
injective fibration and $X\to R_PX$ is an objectwise equivalence
for an arbitrary base $P$.
\end{lemma}
\begin{proof}
The fibration assertion follows by pullback. At $t$ choose a vertex
$v$ of $P(t)$, or equivalently a map $\T(t,-)\to P$. The augmentation
$Q\T(t,-)\to\T(t,-)$ is a weak equivalence between cofibrant objects
in the projective slice over $P$ via $v$. Mapping it into the
fibrant object $X\to P$ of that slice gives precisely the comparison
\[
 X(t)_v \longrightarrow (R_PX)(t)_v.
\]
Thus the two Kan fibrations over $P(t)$ agree up to weak equivalence
on every vertex fiber. Over a simplex the inclusion of any vertex
induces weak equivalences on total spaces by right properness.
Pass to the whole base by its skeletal filtration. Pullback preserves
the attaching pushouts along monomorphisms and their union, so the
gluing lemma applies. This proves the claim without assuming
$\eta_P$ to be a weak equivalence.
\end{proof}

\section{Universal parameters and stable constructors}\label{stable}

A factorization chosen for a universal diagram will define an
operation on a particular input by ordinary pullback. The question
is why its first map remains a weak equivalence after that pullback.
The base of the diagram need not be fibrant, and the source of
the map need not be fibrant over the base.

Two examples in simplicial sets explain the factorization we need.
Let $J$ be the nerve of the groupoid on two objects with exactly
one arrow between any two objects. Pulling the trivial cofibration
$\{0\}\to J$ back along the other vertex gives $\varnothing\to *$.
We shall change the parameter of the whole diagram, keeping its
vertices fibrant over that parameter. Also, the equivalence $J\to *$
alone would give no strict extension rule. With motive $J$ over the
point, restriction along this map misses the identity of $J$, since
it gives only constant maps.

Let $P\in\M$ and let $D:\A_K\to\M_{/P}$ be an enriched diagram
such that every $D_a\to P$ is an objectwise fibration. Form the
coend in the slice
\[
 H=W_K\star D=\int^{a\in\A_K}W_K(a)\times D_a .
\]
Given a map $H\to B$ over $P$, where $B\to P$ is an objectwise
fibration, factor it in the localized structure as
\begin{equation}\label{fac}
       H\ \xrightarrow[\sim]{\ j\ }\ L\ \twoheadrightarrow B
\end{equation}
with $j$ a local trivial monomorphism and the second arrow a local
fibration. For a realization we can take $B=P$. For a comparison
$B$ will carry the two prescribed outputs.

\begin{lemma}[Stability]\label{stability}
For every map $g:P'\to P$, the ordinary pullback $g^*j$ is a
local trivial monomorphism. The same holds in every $\M_i$,
for any map there to the restricted parameter object. In the
localized category over the reflection of $P'$ the pulled-back cocone is colimiting.
\end{lemma}
\begin{proof}
First work in the unlocalized injective slice over $P$. It presents
the derived slice. For a fibrant base this follows by computing
mapping fibers, and a fibrant replacement of a general base induces
a Quillen equivalence on slices by objectwise right properness.
Every object in this slice is cofibrant.

The weight $W_K$ is a projective cell complex by the dual of
\cite[arXiv version, Lemma~5.2.9]{RV}. Consequently $W_K\star-$ carries
objectwise weak equivalences of diagrams to weak equivalences in
this slice. Indeed an attachment of a representable weight times
$\partial\Delt m\into\Delt m$ becomes an attachment along
$\partial\Delt m\times D_a\into\Delt m\times D_a$.
The assertion follows by the gluing lemma at each stage and
by passage to unions of monomorphisms. This includes the empty
weight. If the $D_a$ are injectively fibrant over $P$, replace
$H$ by a fibrant object along a trivial cofibration. Mapping the
replacement into any fibrant object gives the space of weighted
cocones up to a trivial Kan fibration, by tensor adjunction.
The dual of \cite[arXiv version, Theorem~6.1.4]{RV} therefore identifies this
cocone as colimiting. A map $H\to L$ to any fibrant object
represents its comparison map from the colimit, by extension
along that trivial cofibration. Indeed any extension agrees with
the original cocone on every simplex of its weight. It gives a map
of cocones identical on the diagram, and the space of extensions
is contractible. We can make this test anew in each slice.

For a general $D$, the maps $D_a\to P$ and $L\to P$ are
objectwise fibrations, the latter by the hypothesis on $B$. Apply
$R_P$ to the enriched cocone. Naturality gives the square
\[
\begin{tikzcd}[column sep=large]
 W_K\star D \arrow[r,"j"] \arrow[d,"\sim"'] &
      L \arrow[d,"\sim"]\\
 W_K\star R_P D \arrow[r] & R_P L .
\end{tikzcd}
\]
The vertical arrows are unlocalized equivalences by Lemma~\ref{relres} and the cell argument. The bottom arrow is the
comparison just identified for the injectively fibrant diagram.
This square is compatible with all base changes. In fact pullback
commutes with tensors and colimits, so
$g^*H\cong W_K\star g^*D$, and $R_P$ commutes with pullback as
above. Thus the same argument proves that both vertical arrows
remain equivalences. Each $R_PD_a$ and the apex $R_PL$ are fibrant
in the injective slice. Thus the right Quillen functor $g^*$
computes the derived pullback of this diagram and cone. Its
comparison map is the pullback of the bottom arrow by the coend
formula. Indeed, writing $b$ for the bottom map, take a new
trivial cofibration $i':W_K\star g^*R_PD\to H'$ with fibrant
target in the unlocalized slice over $P'$. Extend $g^*b$ to
$u:H'\to g^*R_PL$. Then $ui'=g^*b$ on every simplex of the weight.
The preceding colimit test applies to $i'$, and $u$ compares the
two cocones. Derived base change was used only on the diagram
and its apex.

Now reflect to the local category, over the reflected base.
Reflection preserves colimits of total objects, hence colimits
in slices. By \eqref{fac} the bottom comparison becomes invertible.
Left exactness identifies the image of the pulled-back cocone
with its derived base change after reflection. It remains colimiting
by Lemma~\ref{vertex}. Thus the lower comparison after base change
is a local equivalence, and the square proves the same for $g^*j$.
Monicity is preserved by pullback. On $\T_i$ first
restrict the factorization pointwise (so tensors and coends are
unchanged at each probe), using Lemma~\ref{vertex}, and then
repeat the proof for a parameter map defined there.
\end{proof}

For the unit, sum and diagonal constructors, the source $H$ is
already objectwise fibrant over $P$. Both ordinary pullbacks then
compute derived pullbacks before reflection, so left exactness alone
shows that $g^*j$ is a local equivalence. For colimits, resolving
the diagram before taking its weighted cocone is what avoids any
fibrancy assertion about $H\to P$.

\subsection{Representing the input data}

A code for a realization is a local fibration $G\to V$ in
$\M$. A name over $Z$ on $\T_i$ is a map $Z\to V|_{\T_i}$.
We allow $Z$ to be over $\Delt n$. For fixed codes at the vertices,
diagrams on their pullbacks are represented by one object
$P$ of $\M$. The vertices may carry different codes $G_a\to V_a$. Start with the product of the $V_a$ and their pulled back
families $D_a$. Parameterize each
\[
               \A_K(a,b)\times D_a\longrightarrow D_b
\]
over that product by a slice exponential. Take the product of these
objects and impose the unit and composition identities by equalizers.
The latter compare maps out of
$\A_K(b,c)\times\A_K(a,b)\times D_a$. Enriched transformations are
handled by the component maps and naturality equalizers. A name on
a further total context $D\to P$ is represented by a dependent
product along $D\to P$ of the desired target of names over $D$.
A boundary condition on a map is an equalizer of restrictions.
These constructions represent the data as sets, before deriving
any mapping spaces.

This description applies equally to $Z\to P|_{\T_i}$. Such a
map is a map $\Sigma_i Z\to P$. The slices $(\M_i)_{/Z}$ and
$\M_{/\Sigma_i Z}$ are canonically identified, since an object
over $\Sigma_i Z$ acquires its label by composition. In these
slices the pulled-back families, their maps and all their
dependent data coincide. This proves the representing property
for all the parameters above, including the dependent products.

Fix the operation, its shape $K$ when present, the global input
labels and, for a boundary problem, its dimension $m$. The degree
$n$ of the context enters through $Z\to\Delt n$ and does not
index the choice of $P$. Write $\chi_i(d):Z\to P|_{\T_i}$ for the
classifying map of data $d$ at $i$. For $\sigma:i\to j$ and any
$u:Z'\to\sigma^*Z$, the representing bijection gives
\[
               \chi_j((\sigma^*d)[u])
                    =(\sigma^*\chi_i(d))u .
\]
Both sides have the same target, the restriction of the one
global parameter. On total objects the substitution sends
$(\tau,z')$ to $(\tau\sigma,u_\tau(z'))$. Precomposition is
strictly associative even when labels merge. Evaluating either side on the universal data
gives the same arrows by the pairing identities. This proves the
equality also for data on a telescope, using $q$ at each stage.
The formula includes changes of external simplex by taking $u$ to be
$Z'\to\theta^*\sigma^*Z\to\sigma^*Z$ for $\theta:[k]\to[n]$.
In particular a label remains part of the
data on restriction, even if two global codes restrict to the
same fibration. Otherwise a single input after a transition could
inherit two different choices of operation.

\subsection{Extension with a prescribed boundary}

Choose \eqref{fac} once for the universal diagram. Given a motive
code, enlarge $P$ by the name of that motive on $L$, then by the
data of \eqref{lifting}. In the case of a lifting problem of dimension
$m$ the domain of the lift is
\begin{equation}\label{boundary}
 (\Delt m\times H)\amalg_{\partial\Delt m\times H}
              (\partial\Delt m\times L)\ \into\ \Delt m\times L .
\end{equation}
Here $H$ and $L$ are pulled back to the enlarged parameter.
The maps on these two pieces and their agreement are represented
by the preceding construction. Lemma~\ref{stability} and the
simplicial model axiom make \eqref{boundary} a local trivial
monomorphism. Choose a lift against the motive fibration $p_C:L.C\to L$ there.
At $m=0$ this gives the exact equations
\[
        p_C\dep(t)=\id_L,\qquad \dep(t)j=t .
\]
At higher $m$ it also gives exactly the prescribed section on the
boundary. Pulling the chosen lift back along the unique classifying
map gives the chosen operation on every instance. Strict stability
follows from the substitution identity for classifying maps.

\section{Realizing a whole diagram}\label{realize}

\begin{proposition}\label{lifts}
Every $NI\to\Log$ for $I$ a $\V$-small ordinary category is equivalent to the
semantics of a strict $I$-diagram of split models.
\end{proposition}
\begin{proof}
\emph{Contexts and types.}
Use the probes of Section~\ref{ambient}. At $i$ a context in degree
$n$ is a local fibration $Z\to\Delt n$ on $\T_i$ whose vertex
fibers lie in the essential image of \eqref{yon} after localization.
Take all maps over $\Delt n$. At $n=0$ this is the full simplicial
category of local fibrant representatives of the image. The mapping
spaces are derived, so its coherent nerve is equivalent to $E_i$.
For arbitrary $n$ the test \eqref{frame} is the pullback
\[
 h_c(Z)\cong \Delt n\times_{\Map(c,\Delt n)}\Map(c,Z).
\]
The map from $\Delt n$ uses constant families on $c$. The simplicial
model axiom gives the required fibration since $c$ is cofibrant.
The display test follows by pulling back the mapping fibration over
$\Map(c,Z)$. The terminal context is the identity of $\Delt n$.

Use the preceding global codes and names, requiring each evaluated
total context to have the same vertex property. Terms are lifts
of the name through its code, with substitution by precomposition.
The fiber of the context extension over a simplex of the base is
the set of its lifts. Thus pairing, the generic term, and changes
of simplex satisfy the split equations. Display pullbacks
are derived on vertices. The property is stable under substitution
by the finite-limit assertion for \eqref{yon}. Factor any arrow between
degree-zero contexts into a local trivial monomorphism followed by a local
fibration $G\to Z$. By Lemma~\ref{vertex} its total map
$\Sigma_iG\to\Sigma_iZ$ is a global code. Name it by the graph
$Z\to(\Sigma_i Z)|_{\T_i}$, adjoint to the identity. In the fiber
at $(j,\sigma,d)$ this includes the $\sigma$-summand. Pulling
back selects exactly the original family, proving coverage.

\emph{Formation and gluing.}
Use \eqref{fac} over the parameter for a diagram with $B=P$ and
use the resulting $L\to P$ as the new code. The vertex property
follows from Lemma~\ref{stability} and closure of the images under
the indicated colimits. The cocone is colimiting in
the full slice of the image. The lift along \eqref{boundary}
supplies its dependent extensions. For a transformation $Y\to D$, over its
parameter $P'$ use the already chosen $L_D$ and factor
\[
             H_Y\longrightarrow H_D\longrightarrow L_D
       \quad\text{as}\quad H_Y\overset{\sim}{\hookrightarrow}
              G\twoheadrightarrow L_D .
\]
The new code has base this universal $L_D$ over $P'$. Its name is
the map there from the evaluated $L_D$. Stability applied over $P'$
gives the total-colimit assertion. For a cartesian family the
squares to its colimit are pullbacks by \eqref{vk}. More explicitly,
the family comes from a unique object over the colimit up to
contractible choice, and its total object is the colimit of the
family by universality. The operation thus realizes descent.

\emph{Representatives of coherent families.}
Fix a degree-zero base $x$ representing $x_0\in E_i$ and a
named diagram $D$ over it. Consider an arrow to $D$ in
$\Fun(K,(E_i)_{/x_0})$. In the ambient localized slice this
requires the total object of its source at every vertex to be in
the essential image of \eqref{yon}. We claim that the arrow has
a strict representative up to equivalence over $D$.
Use the projective diagram category on $\A_K$ with values
in the localized slice over the given degree-zero context
\cite[Proposition~4.2.4.4 and Remark~4.2.4.5]{HTT}. Represent the arrow by a strict
map from a projectively cofibrant replacement into the objectwise
fibrant diagram $D$. Factor it as a projective trivial cofibration
followed by a projective fibration. Both changes of source
are pointwise equivalences. Thus the new source is objectwise
fibrant and still has the required vertex property. Its displays
can be named by the graph construction above. The identifications
of these displays with the new source are isomorphisms over the
context, so conjugating the structure maps gives a strict
transformation of named displays. The chosen map represents the
original arrow in the derived slice over $D$, since a homotopy
of maps into the fixed target identifies their objects in this
slice. Cartesianness is invariant under this replacement. This verifies the coverage of
derived cartesian families without postulating strict naturality of
their representatives.

\emph{Finite constructors.}
For unit and sum factor $P\to P$ and $P.A.B\to P$ over their
respective parameters. For identities factor the diagonal
$P.A\to P.A.A[\pi]$. Each target is a composite of display
fibrations over $P$. The source and output are equivalent after
every change of the parameter $P$ by the last observation following
Lemma~\ref{stability}. The same lift \eqref{boundary} gives their
eliminators. In the identity case we enlarge the parameter for $A$
by the motive and the reflexivity data. We pull the entire diagonal
factorization back along this enlarged parameter over $P$. This
does not use stability of a trivial cofibration under arbitrary
maps into the pair context $P.A.A[\pi]$. Likewise for gluing any
extension uses a change of the transformation parameter $P'$.

\emph{Transitions.}
All output codes are global. Along $\sigma:i\to j$ restrict the contexts,
maps and names and keep the labels of codes unchanged. Hence all
structure is strictly preserved, including the chosen lifts.
Indeed for $i\xrightarrow{\sigma} j\xrightarrow{\tau}k$ the two restrictions have the same
underlying families at every probe $(h,\rho,d)$ of $\T_k$,
since both read the entry at $(h,\rho\tau\sigma,d)$. The classifying
map formula of Section~\ref{stable} identifies both evaluations
of each chosen operation with the evaluation at that same family.
The semantic comparison is given on the whole diagram by the
enriched functors $c\mapsto R y_i(c)$. Their restrictions agree
by \eqref{yon} and Lemma~\ref{res}, and they are pointwise
DK equivalences onto the indicated presentations. The size
reduction of Section~\ref{size} below gives models of the stipulated
size.
\end{proof}

In particular a coherent group action on a logos, with
$\V$-small group, is represented on a split model by strict
automorphisms. The inverse equations hold because the transitions
form an ordinary functor. For a single geometric functor we get
an actual strict arrow between two realizations. It does not yet
connect those realizations to two previously fixed models. We now
construct that comparison.

\section{Relations between fixed models}\label{relation}

Let $M^0,M^1:I\to\Spl$ be given strict diagrams and
$\alpha:\sem M^0\simeq\sem M^1$ a specified equivalence. Apply
\eqref{common} to $C^e_i=\ctxs(M^e_i)$, for $e=0,1$, and form the
category $\T$ of probes from the middle term $C$ of that span. Write $F^e_\sigma$ for the given
strict maps. We construct a third diagram $D$ with strict projections
\begin{equation}\label{bridge}
           M^0\ \xleftarrow{\ \pi_0\ }\ D\
                     \xrightarrow{\ \pi_1\ }\ M^1.
\end{equation}
The two projections will be pointwise weak equivalences and the
path represented by this span will be homotopic to $\alpha$
relative to the two ends. The context comparison comes first.
It will determine which names of types we can admit.

\subsection{Evaluation at the endpoints}

For $x$ of degree $n$ at $i$ define on $\T_i$
\begin{equation}\label{eval}
       p^e_i(x)(j,\sigma,c)=h_{u^e_jc}(F^e_\sigma x),\qquad
       b^e_i(x)=R_n p^e_i(x).
\end{equation}
Both presheaves lie over $\Delt n$. For
$\tau:j\to h$ and $a\in C_h(d,F_\tau c)_k$, the action from
$(j,\sigma,c)$ to $(h,\tau\sigma,d)$ is
\[
  (\theta,r)\longmapsto
   \big(\theta,F^e_\tau(r)\circ u^e_h(a)\big).
\]
Here $u^e_h(a)$ is an arrow of constant contexts in degree $k$.
Strict naturality of $u^e$ identifies its target with the source
of $F^e_\tau(r)$ and gives the action law.
In particular
\[
       \sigma^* b^e_i(x)=b^e_j(F^e_\sigma x)
\]
in the fiber convention. All these assignments respect simplicial
parameters. For instance an $m$-simplex of maps acts on a point
of \eqref{frame} over $\theta$ and $\alpha':[k]\to[m]$ by
$f_{\theta,\alpha'}$. The strength of $R$ gives the same action
on the resolved evaluations. They take comprehension pullbacks to
pullbacks, by \eqref{frame} and preservation of limits.

We need literal equality under successive restrictions. Fix $t\in\T_i$, $\theta:[k]\to[n]$ and put
$Q_t=Q\T_i(t,-)$. A point of $b_i^e(x)$ over $\theta$ is a map
$Q_t\times\Delt k\to p_i^e(x)$ over $\theta\pr_2$. Record it
by the compatible array of arrows
\[
 r_{s,a,\beta}:(u^e_h d)_l\longrightarrow
                     (\theta\beta)^*F^e_\rho x,\qquad
 s=(h,\rho,d),\quad a\in Q_t(s)_l,\quad \beta:[l]\to[k].
\]
Compatibility means naturality in the probe and the simplex.
We use the underlying strings of Lemma~\ref{res}
as indices, so $\rho$ is determined by $t$ and the string. A simplex restriction $\gamma$
acts by replacing $\beta$ by $\gamma\beta$ in the array. For $\delta:[n']\to[n]$ and
$\theta:[k]\to[n']$, the fiber for $\delta^*x$ at $\theta$ is
the fiber for $x$ at $\delta\theta$, since
$\theta^*\delta^*x=(\delta\theta)^*x$. A change of target by $f$ acts by
postcomposition with the corresponding component of $F^e_\rho f$.
On reindexing along $\sigma$ the underlying strings stay fixed
and the terminal label $\rho$ in the new family reads the old
label $\rho\sigma$. The equality $F^e_\rho F^e_\sigma=F^e_{\rho\sigma}$
therefore identifies the entries themselves. These descriptions give literal composition laws and
commutation of the changes, with the indicated arrays used as the
fibers. They do not require a choice of isomorphisms between
independently selected fibrant replacements.

By \eqref{frame} and Lemma~\ref{relres} each $b_i^e(x)$ is
injectively fibrant over the simplex. In degree zero there are
natural objectwise equivalences
\begin{equation}\label{identified}
 y_i(c)\ \longrightarrow\ p^e_i(u_i^ec)\
              \longrightarrow\ b^e_i(u_i^ec)
\end{equation}
from the DK equivalences on homs and the bar augmentation. In the
injectively fibrant presentation the first arrow induces
$Ry_i(c)\to Rp_i^e(u_i^ec)=b_i^e(u_i^ec)$, an equivalence by
Lemma~\ref{res}. These comparisons commute with every transition.
Since $u_i^e$ is essentially surjective, each $x$ in degree zero
is equivalent to some $u_i^ec$. The enriched functor $b_i^e$ sends
this equivalence to a simplicial homotopy equivalence. Hence all
$b_i^e(x)$ in degree zero are local fibrant, and \eqref{identified}
and Yoneda give full faithfulness on derived mapping spaces.
In particular $b_i^e$ preserves finite limits and small colimits.
Each display goes to an injective fibration by \eqref{frame}
and Lemma~\ref{res}, hence in degree zero to a local fibration
since both ends are local fibrant.

\subsection{Contexts of the relation}

In degree $n$ a context of $D_i$ is a triple
\begin{equation}\label{triple}
     (x^0,x^1,Z),\qquad
     Z\twoheadrightarrow
       b^0_i(x^0)\times_{\Delt n}b^1_i(x^1)
       \quad\text{in }\M_i .
\end{equation}
Here the arrow is a local fibration over the indicated product. We require the two
projections from $Z$ to be local equivalences at every vertex of
the simplex. An arrow consists of two endpoint maps and a map of
the $Z$'s over their evaluations, with literal commutativity.
In particular a relation includes its two maps to the endpoints.
Use split fibers for changes of simplex. The terminal object has
terminal endpoints and $Z=\Delt n$. Indeed each endpoint test
on a terminal context is terminal over the simplex, and the
relative resolution preserves that terminal object. We use the
unique maps in these coordinates. Reindexing along $\sigma:i\to j$ together
with the given endpoint transitions defines strictly composable
functors.

For $X=(x^0,x^1,Z)$ and $Y=(y^0,y^1,Z')$ in degree $n$ write
$B(Y)=b^0_i(y^0)\times_{\Delt n}b^1_i(y^1)$. With mapping spaces
taken in $\M_i$ over $\Delt n$, there is a natural isomorphism
\[
 [X,Y]_n\cong
 \left(\prod_{e=0,1}[x^e,y^e]_n\right)
             \times_{\Map_{/\Delt n}(Z,B(Y))}
                    \Map_{/\Delt n}(Z,Z').
\]
The first map to the base evaluates the endpoint arrows and
precomposes with $Z\to B(X)$. To recover the last factor from
an $m$-simplex of compatible arrows, take a $k$-simplex $z$ of
$Z$ at a probe, with image $\theta$ in $\Delt n$. On
$(z,\alpha)$ read the third component at $(\theta,\alpha)$ on
$(\id_{[k]},z)$ in $\theta^* Z$. This gives $Z\times\Delt m\to Z'$
by compatibility. Pulling back and evaluating at each $\alpha$
reverses the construction. The pullback equation is exactly
commutation with the two projections. Taking equalizers over a
base gives the slice formula, which iterates on telescopes.
This identification requires no Kan condition for arbitrary
degree-$n$ sources.

\begin{lemma}\label{ctxequiv}
Both projections on degree-zero context categories are DK equivalences.
The resulting comparison of diagrams represents $\alpha$.
\end{lemma}
\begin{proof}
At degree zero all objects in \eqref{triple} are local fibrant.
For two triples write $Z,Z'$ for their third coordinates and
$B_e=b^e_i(x^e)$, $B'_e=b^e_i(x'^e)$. Put
$K_e=\ctxs(M^e_i)(x^e,x'^e)$. The mapping space is the strict
pullback
\begin{equation}\label{maps}
 (K_0\times K_1)\times_{\Map(Z,B'_0)\times\Map(Z,B'_1)}
                              \Map(Z,Z').
\end{equation}

The right-hand map to the base of this pullback is a Kan
fibration by \eqref{triple} for $Z'$ and cofibrancy of $Z$.
The other map is a product of equivalences. Indeed
\[
 K_e\longrightarrow\Map(B_e,B'_e)\longrightarrow\Map(Z,B'_e)
\]
is an equivalence by full faithfulness and the equivalence
$Z\to B_e$. Thus projection from \eqref{maps} to $\Map(Z,Z')$
is an equivalence. So is its composite with postcomposition by
$Z'\to B'_e$. This composite factors through projection to $K_e$
and the displayed equivalence. Each projection to $K_e$ is
therefore an equivalence, and even a trivial Kan fibration since
$K_{1-e}$ is Kan.

Each endpoint has an equivalent representative at the other end
by \eqref{identified}. Represent the equivalence by a map between
local fibrant objects and factor its graph into the product as
a local trivial monomorphism followed by a local fibration. This
gives \eqref{triple} with both projections equivalences.

To identify the path, let $\mathcal H_i$ be the full simplicial
category of local fibrant representatives of the image of $y_i$.
It is a diagram under restriction. Write $z$ for the functor
selecting the third coordinate of each triple. There are enriched
natural transformations of diagrams
\[
 b^0u^0\ \longleftarrow\ Ry\ \longrightarrow\ b^1u^1,
 \qquad
 b^0\pi_0\ \longleftarrow\ z\ \longrightarrow\ b^1\pi_1 .
\]
The first pair comes from \eqref{identified}. For the second,
naturality on every simplex is exactly the commutativity in
\eqref{maps}. These transformations commute with all transitions
in $I$. Each gives a simplicial functor out of the product of
its source with the walking arrow and hence a coherent natural
transformation after taking nerves. Their components are
equivalences, so these are paths in the relevant mapping spaces
of diagrams. All of $b^e$ and $Ry$ are equivalences onto
$\mathcal H$. In the homotopy category of diagrams the two pairs give
\[
 [b^0][u^0]=[b^1][u^1],\qquad
 [b^0][\pi_0]=[b^1][\pi_1].
\]
Cancellation gives $[\pi_1][\pi_0]^{-1}=[u^1][u^0]^{-1}=[\alpha]$
on contexts.
The calculation can be made in the surrounding universe, since
the inclusion of the smaller categories is fully faithful on
diagram categories. By the observation after \eqref{common} it
is equality of path classes with fixed endpoints in the core of
$\Fun(NI,\Log)$. Checking only the classes at each $i$ would not
establish this conclusion.
\end{proof}

\subsection{A global object of endpoint judgments}

To choose operations simultaneously we must evaluate the type
and term judgments of the endpoints on all probes. Put
\begin{equation}\label{namespresheaf}
 U_e(j,c)_k=\Ty_{M^e_{j,k}}((u^e_jc)_k),\qquad
 \dd_e(j,c)_k=\coprod_{A\in U_e(j,c)_k}\Tm(A).
\end{equation}
A change of probe acts by transition and substitution, including
substitution by $k$-simplices. Here $U_e$ records external type
names and has no internal universe structure. The map $\dd_e\to U_e$ is an
objectwise fibration. In fact an $n$-simplex of $U_e(j,c)$ is a type
over $(u_j^ec)_n$. Lifting a horn of terms above it amounts to
lifting against the display map in \eqref{frame} with underlying
base map the identity of that constant context. Indeed terms
of the reindexed type are exactly the maps into the display over
this identity. This uses the
fibration condition over every simplex.

Put $U=RU_0\times RU_1$, $\dd=R\dd_0\times R\dd_1$.
Then $\dd\to U$ is an injective fibration. For a type $A$ on $x$
at endpoint $e$ there is a natural map $b^e_i(x)\to RU_e$ and
a pullback identification
\begin{equation}\label{square}
 b^e_i(x.A)\ \cong\
 b^e_i(x)\times_{RU_e}R\dd_e ,
\end{equation}
where global objects on the right are restricted to $\T_i$.
Before applying $R_n$, this says exactly that a map into $x.A$
is a pair consisting of a map into $x$ and a term of the reindexed
type. Apply $R$ and pull back along the parameter simplex to get
\eqref{square}. In the array description the isomorphism sends
each arrow to its base component and its term. For a substitution
$u$ the arrow $q_A(u)$ changes only the base component and retains
the term. Thus the isomorphisms for a telescope are compatible
with all changes of probes, simplex and context.

\subsection{Types and comprehension}

A type on a relation must supply a relation on the two total
contexts. Its global label consists of
\begin{equation}\label{code}
           V\to U,\qquad G\twoheadrightarrow V\times_U\dd,
\end{equation}
where the second map is a local fibration in $\M$. A type over
\eqref{triple} consists of two endpoint types $A^e$, a label, and
a name $v:Z\to V$ on $\T_i$ over the pair of endpoint names from
\eqref{square}. Comprehension has endpoints $x^e.A^e$ and third
coordinate $Z.G=Z\times_VG$. By \eqref{square},
\[
      Z.G\twoheadrightarrow
       Z\times_{b^0_i(x^0)\times_{\Delt n}b^1_i(x^1)}
          \big(b^0_i(x^0.A^0)\times_{\Delt n}b^1_i(x^1.A^1)\big)
\]
is a local fibration. The target maps by a local fibration to the
product of the new endpoints by \eqref{triple}. A name is admitted
only when $Z.G$ projects by local equivalences to the new endpoints on
vertices. This last condition would not follow from the fibration
alone.

For substitution keep the label, substitute both endpoint types
and precompose $v$. The resulting square on $Z.G$ is a pullback.
To check admissibility, work at a vertex and put
$B_e=b_i^e(x^e)$ and $B_{e,A}=b_i^e(x^e.A^e)$ there. We have
\[
        Z.G\longrightarrow Z\times_{B_e}B_{e,A}
                       \longrightarrow B_{e,A}.
\]
The second map is an equivalence by the derived pullback test
and $Z\simeq B_e$. The composite is an equivalence by admission,
so the first map is an equivalence over $Z$. Both of its objects
are fibrant over $Z$. Indeed each $B_{e,A}\to B_e$ is a local
fibration at this vertex, and the relative map defining $Z.G$
is a local fibration. Pullback along a substituted $Z'\to Z$
preserves this equivalence of fibrant objects because it is right
Quillen, with postcomposition as left adjoint. By the endpoint
display pullbacks and $Z'\simeq B'_e$ the new projection is an
equivalence as well. The argument uses no locality requirement
on the single map $G\to V$ for an arbitrary label.

A term is a pair of endpoint terms together with a section
$Z\to Z.G$ over the evaluations of those terms. A map of triples into
the comprehension is exactly a base map and such a term after
substitution, by the pullback formula. This proves all pairing and
projection identities, including their preservation by both functors
in \eqref{bridge}.

\begin{lemma}\label{cover}
The context and type data above satisfy \eqref{frame} and display
coverage.
\end{lemma}
\begin{proof}
Fix a degree-zero source triple with third coordinate $Z_0$.
For a target \eqref{triple}, a simplex of \eqref{frame} consists of
two endpoint simplices over the given parameter and a compatible map
from $Z_0$ times the test simplex into $Z$. Fill horns first at the
endpoints by their frame conditions. The remaining lift is against
\eqref{triple} with source inclusion
$Z_0\times\Lambda^k_r\to Z_0\times\Delt k$. It exists by the
simplicial model axiom. For a display use the endpoint display
fibrations, then the relative fibration for $Z.G$ over the prescribed
base and new endpoints. This proves both assertions of \eqref{frame}
without assuming that the simplex is Kan.

By Lemma~\ref{ctxequiv} projection to endpoint zero induces an
equivalence also on the derived slices over a fixed triple.
It suffices to cover the projected arrow. Choose a display $A^0$ for it and a
corresponding display $A^1$ at the other endpoint using the
equivalence of slices furnished by $b_i^0,b_i^1$ and the two
projections from $Z$. In the slice over $Z$ the two objects
\[
          Z\times_{b_i^e(x^e)} b_i^e(x^e.A^e)
\]
are equivalent by construction. Both are fibrant there. Represent
the equivalence by a strict map over $Z$ and factor its graph into
their fiber product as a local trivial monomorphism followed by a
local fibration. This gives \eqref{code} on $\T_i$ with $V=Z$.
Pass to totals and use the graph name as in Section~\ref{realize}.
Indeed the target becomes $\Sigma_iZ\times_U\dd$, so the total
map is a label by Lemma~\ref{vertex}. The graph factorization proves
admissibility. The resulting display represents the required arrow.
\end{proof}

\section{Preserving both computation rules}\label{compute}

A solution of \eqref{lifting} in the middle model has three
coordinates. Its first two are already specified by the endpoints.
The third must be a section over that particular pair. We construct
it by first expressing the endpoint operations as maps of presheaves.
This puts the two prescribed sections in the target of a single
fibration.

\subsection{Evaluating an endpoint operation}

Fix one operation of Section~\ref{spec}, including its external
shape $K$ or dimension $m$ when applicable. For its list of inputs
define $P_e(j,c)_k$ to be the set of such lists at the endpoint
context $(u_j^ec)_k$. This includes the enriched diagram equations
when present. A motive is recorded on the actual endpoint
comprehension of the previously formed type. A section on a boundary
is recorded with the whole boundary and its compatibility. Each
list defines an object of $\M$ by strict stability of the endpoint
structure, just as in \eqref{namespresheaf}. Forgetting inputs and
taking the chosen output are maps on these objects, with the
appropriate dependent arguments for outputs on extended contexts.
For example a $k$-simplex of a list for extension of dimension $m$
includes the whole $m$-simplex of lifts at the context of degree $k$
and the section on $\partial\Delt m$ there. The probe operators
change $k$ and act on these data by substitution. They leave $m$
fixed. Thus the presheaf of lists imposes no extra equations between
choices of extensions in different dimensions.

An input type $A$ gives
$\kappa_A:P_e\to U_e$. Its evaluated total space is
$P_e\times_{U_e}\dd_e$.
For a second type $B$ over this total space, the corresponding map
$\kappa_B:P_e\times_{U_e}\dd_e\to U_e$ is obtained by substitution along
the pair consisting of the identity and the displayed term.
For a diagram input let $T_{e,a}=P_e\times_{U_e}\dd_e$ use the
name at vertex $a$. The diagram arrows give evaluations
\[
 \A_K(a,b)\times T_{e,a}\longrightarrow T_{e,b}.
\]
At degree $k$ evaluate the parameterized arrow on the chosen
$k$-simplex of $\A_K(a,b)$ and on the given term. For a cocone use
$W_K(a)$ in place of $\A_K(a,b)$. Evaluation of a section, of
a boundary and of an extension works by the same rule. Substitution
and pairing imply the action and restriction equations. This gives
maps of presheaves even for a motive on a nonconstant family.

Apply $R$ to these evaluations, using the strength in
Lemma~\ref{res} for the external factors. Products over a base,
the equations and the evaluation formulas are preserved via
this strength. No preservation of function objects is required.
For instance, for an external object $S$, the map
$S\times RX\to R(S\times X)$ followed by the resolved evaluation
is the enriched action on the original family of maps. The product
and diagonal identities for this strength give the composition and
boundary equations. In all that follows we use the product of
the two resolved parameter objects and the two resolved evaluations.

An actual input over a triple produces a map from $Z$ to this
product. Before resolution a point of $p_i^e(x^e)$ acts by
substituting the entire input along its probe map. For instance,
if $d_e$ is an input at $i$ and a point at $(j,\sigma,c)$ is given by
$(\theta,r)$, the map $p_i^e(x^e)\to P_e|_{\T_i}$ has value
\[
               (\theta^*F^e_\sigma d_e)[r].
\]

Apply $R$ and restrict along \eqref{Rn}. Write the two resulting
maps, before and after projection from the third coordinate, as
\[
 b_i^e(x^e)\xrightarrow{\ \widetilde\lambda_i^e(d_e)\ }
         RP_e|_{\T_i},\qquad
 \lambda_i^e(d_e)=\widetilde\lambda_i^e(d_e)\pr_e:Z\to RP_e|_{\T_i}.
\]
For a substitution of triples with third coordinate $u:Z'\to Z$,
strict substitution at the endpoint and commutativity of the
triple give the new map $\lambda_i^e(d_e)u$. Reindexing satisfies
the same identity by $F^e_\tau F^e_\sigma=F^e_{\tau\sigma}$.

For the second type $B$ above, the map on $b_i^e(x^e.A)$ is,
in the pullback coordinates of \eqref{square},
\[
 R\kappa_B\big(\widetilde\lambda_i^e(d_e)\pr_1,\pr_2\big)
       : b_i^e(x^e.A)\longrightarrow RU_e|_{\T_i}.
\]
Indeed, before resolution a term $a$ over the probe map $r$
satisfies
\[
 B[\langle r,a\rangle]=(B[q_A(r)])[\langle\id,a\rangle].
\]
For a map of displays $f:A\to A'$ the corresponding identity is
$q_{A'}(r)f[r]=f q_A(r)$. Apply it at every simplex of the
external parameter and then apply $R$ with its strength. This
proves the formula for maps of displays, and iteration proves it
for sections on telescopes. We need these identities only on
actual inputs. A general point of $RP_e$ need not arise that way.

For clarity, let $f:S\to[D_a,D_b]_{n,/x}$ be a family of maps
of endpoint displays, with $S$ a simplicial set. Evaluate at
$w\in S_k$ and a point of $b_i^e(D_a)$ over $\theta:[k]\to[n]$.
Use the array of Section~\ref{relation}. At $s=(h,\rho,d)$,
$a'\in Q_t(s)_l$ and $\beta:[l]\to[k]$ the result is
\[
  \big(F^e_\rho(f(\beta^*w))\big)_{\theta\beta,\id_{[l]}}
                \circ r_{s,a',\beta}.
\]
Indeed, the strength supplies $\beta^*w$ at this component, and
the pairing equation gives precisely this composite. For a cocone
or a section on a telescope the computation has the same form with
the appropriate target. In particular evaluation with
$S=\Delt m\times W_K(a)$ restricts on
$\partial\Delt m\times W_K(a)$ to evaluation of the prescribed
boundary. The index $\beta$ changes the probe degree and leaves
the dimension $m$ of the chosen rule fixed.

\subsection{Formation and introduction}

Fix $K$ and a global label \eqref{code} at each vertex. For the
list of endpoint diagram inputs start from $P_*=RP_0\times RP_1$.
Over $P_*$ the endpoint types, the chosen output type and all
their term spaces are given. Add the names of the relation types
by pulling back the respective $V_a$ along the maps to $U$.
The third-coordinate displays are now the pulled back $G_a$.
Add enriched maps between them by the exponential construction of
Section~\ref{stable}. In addition to the diagram equations impose
the equations over the evaluated endpoint maps by equalizers.
Denote the total parameter by $P$, and the universal diagram of
third coordinates by $D$. In particular $D_a\to P$ is an objectwise
fibration. It is pulled back from
\[
       G_a\longrightarrow V_a\times_U\dd\longrightarrow V_a .
\]
The first map is a local fibration and the second is a pullback
of the injective fibration $\dd\to U$.

The chosen endpoint colimit types give $P\to U$. Their
constructors, applied to the terms projected from $D$, give
\begin{equation}\label{twohc}
 H_D\longrightarrow P\times_U\dd .
\end{equation}
For each $a$ this is the prescribed map on $W_K(a)\times D_a$.
The equations on parameters allow it to descend to the coend.
Factor \eqref{twohc} as in \eqref{fac}, once globally. Use
\[
           V_{\rm out}=P,\qquad
           G_{\rm out}=L\twoheadrightarrow P\times_U\dd
\]
as the output label. Its name on any actual input is the unique map
$Z\to P$ over the pair of maps $\lambda_i^e$ with precisely the
specified names and arrows in the third coordinate. The constructor of the relation is the
pullback of $j$. Its two projections are literally
the specified constructors.

We check admissibility at a vertex. Let $A^e$ be the two output
types and use $B_e,B_{e,A}$ as in Section~\ref{relation}. The
target of the pulled-back factorization over $Z$ is
\[
 Z\times_U\dd\ \cong\
 (Z\times_{B_0} B_{0,A})\times_Z(Z\times_{B_1} B_{1,A}).
\]
It is locally fibrant over $Z$ by the two endpoint displays.
So is $Z\times_P L$, by the second map of the factorization.
Thus we can compare cocones in local fibrant objects before we
know that the output name is admissible.

The input diagram on $Z$ projects by objectwise equivalences to
both evaluated endpoint diagrams. These projections are enriched
natural by the equalizers defining $P$. They extend to maps of
cocones because \eqref{twohc} commutes on every
$W_K(a)\times D_a$. The source cocone is colimiting by
Lemma~\ref{stability}. Both target cocones are colimiting by
\eqref{identified} and \eqref{yon}. We may compare total objects
since colimits in a slice are created on total objects. It follows
that the two actual projections of the new apex are equivalences.
This proves admissibility. Lemma~\ref{ctxequiv} now reflects the
colimit into the relation model.

\subsection{The relative lifting square}

Fix the preceding labels and a motive label $(V_C,G_C)$. Enlarge
the endpoint lists so that they record a motive on the chosen
colimit, an $m$-simplex of lifts of the cocone, and the required
section on its simplicial boundary. Take the product of the resolved
new lists and pull $P$ back to it over $P_*$. On the resulting
third coordinate $L$ there is a map to $U$ for the pair of motives
by evaluation on the two endpoint terms of the colimit type.

Add a map $L\to V_C$ over $U$ by a dependent product. Write
$P_C$ for the base after adjoining this motive name. We now
parameterize the lifts on the two pieces of \eqref{boundary}
with their two prescribed projections. Over $P_C$ form
\eqref{boundary} with the
already determined source and target, and write $A$ for its
domain. The motive name and the prescribed
endpoint lifts determine a map $A\to V_C\times_U\dd$. A lift of this map through
$G_C$ is represented by applying the dependent product along
$A\to P_C$ to the pullback of $G_C$ over $A$. This simultaneously
imposes agreement on the intersection and both projection
conditions. No fibration condition on $A\to P_C$ is needed for
this ordinary dependent product. Denote the enlarged base by $P^+$ and
the pulled-back source and target of $j$ by $H^+,L^+$. Let $A_m$
be the domain of \eqref{boundary} formed from $H^+,L^+$.
There is a commutative square in $\M$
\begin{equation}\label{squareind}
\begin{tikzcd}[column sep=large]
 A_m \arrow[r] \arrow[d,hook,"{\sim}"'] & G_C \arrow[d,two heads]\\
 \Delt m\times L^+ \arrow[r,"{(v_C,s_0,s_1)}"']\arrow[ur,dashed]
     & V_C\times_U\dd .
\end{tikzcd}
\end{equation}
The name $v_C:L^+\to V_C$ is pulled back along the projection.
Each $s_e$ is obtained by evaluating the \emph{chosen} endpoint
extension on the corresponding term projected from $L^+$. It is
available on the entire lower left object. Commutativity on the
first piece of $A_m$ is the endpoint computation equality, and
on the second piece it is the prescribed endpoint boundary equality.
The endpoint sections therefore enter the square before the
diagonal is chosen.

The right arrow is the local fibration of the motive label. The
left arrow is locally trivial by Lemma~\ref{stability} and the
pushout product axiom. Choose a diagonal at this parameter object.
Its evaluation on an input classified by $Z\to P^+$ gives a map
from $\Delt m$ times the actual colimit context in the third
coordinate to $G_C$. Pair it with the projection to that context.
The lower triangle makes this a section of the pulled back
comprehension over the two given endpoint sections. The upper
triangle gives the restrictions, since \eqref{boundary} commutes
with every parameter change by preservation of pushouts and
tensors. More explicitly, write $t$ for the lift of the cocone,
$s_\partial$ for the prescribed boundary and
$s=\dep(t,s_\partial)$ for the chosen section. For any substitution
$\sigma$ at the base we obtain
\begin{equation}\label{exact}
\begin{aligned}
 \pi_e s&=\dep_e(\pi_e t,\pi_e s_\partial),&
 s|_{\partial\Delt m}&=s_\partial,\\
 s j_D&=t,&
 s[q_L(\sigma)]&=\dep(t[\sigma],s_\partial[\sigma]).
\end{aligned}
\end{equation}
Here $s j_D$ includes the external factor $\Delt m$ and the
boundary uses the induced substitution on the colimit context.
The computation holds on all of $\Delt m\times W_K(a)\times D_a$.
The last equality uses a single chosen diagonal evaluated along
the unique classifying map. The diagonal itself need not be
unique. At $m=1$ the two boundary sections are given in advance.
We impose no compatibility with independent choices at $m=0$.

\subsection{Gluing and the finite constructors}

For gluing along $Y\to D$, start with the endpoint list for a transformation and
add the third-coordinate diagrams and transformation, with both
projections prescribed. Pull the already formed relation colimit
$L_D$ back along the forgetful map. Evaluation gives the name
$L_D\to U$ of the endpoint glued types. The map
\[
             H_Y\longrightarrow L_D\times_U\dd
\]
uses $H_Y\to H_D\to L_D$ and both chosen gluing cocones.
Factor this map with local trivial first leg and local fibration
second leg. Use $L_D$ as the base of the new label. Its name on an
actual colimit is the induced map to this universal $L_D$.
More explicitly, let $P_D$ classify the target diagram and let
$Q\to P_D$ classify the forgetting of the transformation. Write
$L_D^0$ for the original apex, so $L_D=Q\times_{P_D}L_D^0$.
For $\chi:Z\to Q$ the name is
\[
 Z\times_{P_D}L_D^0\longrightarrow L_D,\qquad
          (z,l)\longmapsto(\chi(z),l).
\]
Composing with the induced substitution on the colimit gives the
name for the composite input. Extension pulls the entire
factorization back along the enlarged parameter $Q^+\to Q$.
Since $L_D$ is objectwise fibrant over the transformation parameter
and $\dd\to U$ is an objectwise fibration, Lemma~\ref{stability}
applies over that parameter. Admissibility follows by comparing
the total colimits of $Y$ as above. The prescribed projections
make the induced cocone a cocone over $L_D$ strictly. If extension
for gluing is included, use \eqref{squareind} with this new first
leg. The total cocone starts at $Y$ and ends at $L_D.G$ over
the original context. Its extension problem uses this telescope,
without choosing an identification with a single display.
For a cartesian transformation descent follows by projection to
either endpoint and reflection of pullbacks by an equivalence.

The finite constructors use the following sources $H$ in the
third coordinate and bases $V$ for the output labels.
\[
\begin{array}{c|cc}
     & H & V\\ \hline
  1 & P & P\\
  \Sigma & P.A.B & P\\
  \mathsf{Id} & P.A & P.A.A[\pi]
\end{array}
\]
Here $P$ includes the relevant endpoint data and third-coordinate
names. In the sum row the name of $B$ is parametrized over $P.A$.
The maps $H\to V$ are the identity, the composite projection
and the diagonal, respectively. In each case
the map $V\to U$ is the evaluated output type, and the endpoint
constructors give $H\to V\times_U\dd$. Factor as before. All
sources and targets used in the stability test are objectwise
fibrant over $P$. In particular for $\mathsf{Id}$ it is the two
terms projected from $P.A.A[\pi]$ that evaluate the endpoint
identity types. The reflexivity maps are evaluated on their
common restriction to $P.A$. The output label has base
$P.A.A[\pi]$, whereas the lifting problem for elimination is
parametrized over $P$ with the motive and boundary adjoined.
Thus the stability test changes the parameter of the whole
diagonal factorization. For $\chi:Z\to P$ the name on the pair
context takes $(z,a,b)$ to $(\chi(z),a,b)$, and extension
pulls the factorization back along $P^+\to P$. On vertices the two endpoint constructors and
the new constructor are equivalences on total contexts, so
admissibility follows by two out of three. Equation \eqref{squareind}
gives exactly the required dependent eliminators, including the
computation at reflexivity.

\begin{proposition}[Comparison with prescribed path]\label{span}
The span \eqref{bridge} can be chosen in strict diagrams of split
models. Its two projections are pointwise in $W$ and it represents
the given path class.
\end{proposition}
\begin{proof}
The constructions of Sections~\ref{relation} and \ref{compute}
define all operations. In particular they work on diagrams with
arbitrary named inputs, so they apply to a previous output as
well. First choose formation and introduction, then gluing, then the
extensions for fixed input labels. The construction of an operation
uses only earlier operations and its input data. The data of
each new operation were chosen on the whole of $\T$ once for its
list of labels. The equations for $\lambda_i^e$ and for the
classifying maps of Section~\ref{stable} show that substituting,
reindexing along a transition, and then substituting again
evaluates the same universal map as the composite change. This
applies also to \eqref{squareind} at each fixed $m$. Thus
transitions in $D$ are strict,
and \eqref{squareind} proves strictness of its two projections.
Lemmas~\ref{ctxequiv} and \ref{cover} give the semantic requirements
and the specified path. We need no functorial choice of the
factorizations as the path or the index category varies.
The size assertion follows below.
\end{proof}

\section{Size and completion of the argument}\label{size}

\subsection{Closing a set of names}

The intermediate constructions use all global labels. The collection
of these labels need not be $\W$-small, even though each individual
label is. All the categories of
probes and all endpoint data in \eqref{common} are $\W$-small.
The parameter objects for a fixed list of labels are $\W$-small,
as are the factorizations, diagrams of test data, and individual
lifts. We can make the choices in the surrounding universe.

In Propositions~\ref{lifts} and \ref{span} the degree-zero context
category is essentially $\V$-small, by \eqref{yon} or by
Lemma~\ref{ctxequiv}. Choose a $\W$-small set of representatives
at every vertex and include the terminals in all degrees. In
Proposition~\ref{lifts} include all the $Ry_i(c)$ to retain the
specified diagram comparison. Whenever
a context is included retain all maps between included contexts in
that degree. Close the resulting data simultaneously under the
following operations.
\begin{enumerate}
\item Include all simplex restrictions and transitions in $I$.
Include the substituted named types, their comprehension objects,
and all their terms.
\item For every arrow between retained degree-zero contexts choose
one of the display representatives proved to exist above, including
the name, the total context and a witness to the equivalence
in the slice.
\item Include the outputs of all operations on retained data,
including the chosen extensions for every retained motive and
boundary in every external dimension.
\item In Proposition~\ref{lifts} also include, for every coherent
arrow between degree-zero display diagrams in the retained
model slice, a strict
representative over the target constructed in that proof. Include
its named displays and the data witnessing the equivalence over
the target. This step retains the additional assertion about
representatives of cartesian families in those realizations.
\end{enumerate}
At each stage the collection remains $\W$-small. For example a
diagram is specified by a small shape, its vertex names and maps in
the already retained hom sets. A coherent arrow uses the small
shape $K\times\Delt1$, and an equivalence over the target can be
witnessed using a triangle of diagrams with an equivalence on
sources. All arities, including the compatible
families used to define the external mapping spaces, are of size
less than $\kappa$. To see the bound explicitly, let $\lambda$ be
the inaccessible bound of $\W$. Choose $\kappa\le\nu<\lambda$
bounding all retained names, objects and arrows in all degrees
and the arrows of $I$. Each transition
is applied separately. There are at most $\kappa$ small shapes
and at most $\kappa\cdot\nu^{<\kappa}<\lambda$ inputs, each
adding $\W$-small data. Regularity of $\lambda$ also allows all
maps between the newly retained contexts. Iterate for $\kappa$ stages and take the union.
By regularity, the data of each particular input in the union
have appeared together at some earlier stage. This proves closure. All hom simplicial sets between the
retained degree-zero objects are unchanged because we retained all
maps and included constant restrictions. Consequently the Kan and
display tests are unchanged on the retained data. The resulting $\W$-small model
still covers its slices, and inclusion induces a pointwise
equivalence. The two projections of the comparison restrict to
actual maps into the original endpoints. The paths used in
Lemma~\ref{ctxequiv} restrict along the same inclusion, hence its
calculation of the path class still applies. This argument changes no
chosen operation on an input that has been retained.

Finally consider any coherent arrow with retained named target
in the resulting degree-zero slice. The display equivalence of
Section~\ref{spec} induces an equivalence on $K$-diagrams, so
replace its source by a retained named diagram and precompose.
The fourth closure step gives a strict representative of the
composite. The source equivalence identifies this composite with
the original arrow over the unchanged target.

\subsection{The split comparison}

Fix a $\V$-small ordinary category $I$. Apply the test at the end
of Section~\ref{test} to $\sem$ with this extra index.
For each finite poset $J$ the category $I\times J$ is again
$\V$-small. Proposition~\ref{lifts} supplies the first hypothesis
and Proposition~\ref{span} the second on this product. This proves
\eqref{strong}, the
left arrow of \eqref{comparison} and the assertion about diagrams
of split models.

In particular for fixed $M,N$ the comparison on mapping spaces
\begin{equation}\label{full}
 \Map_{\Spl[W^{-1}]}(M,N)\ \simeq\
             \Fun_{\geo}(E_M,E_N)\core
\end{equation}
is an equivalence of spaces. Given a geometric functor $E_M\to E_N$,
apply Proposition~\ref{lifts}
to the arrow and Proposition~\ref{span} to the two endpoint
comparisons. This produces a zigzag with a single forward geometric arrow
between the two new presentations and weak equivalences relating
its ends to $M,N$. Taking the homotopy fiber of \eqref{strong} at
a fixed diagram proves contractibility of the space of realizations
\emph{with an identification} of the underlying diagram. Forgetting
the identification permits automorphisms. Neither statement asserts
that the set of possible fillers on a fixed carrier is a singleton.

\section{The marked-array presentation}\label{array}

For the right arrow of \eqref{comparison}, the key step is to
pass from free interpretations to arbitrary strict algebras.
The argument with the counit has a precedent for algebraic
fibrant objects in \cite[Lemma~2.19 and Theorem~2.20]{Nik}.
Here the choices satisfy bisimplicial equations. We use a model
structure only on the underlying arrays.

A raw array is a simplicial presheaf on the category of horizontal
simplices with one additional sort for each certificate shape
\cite[Section~2]{II}. Its underlying simplicial space records
contexts and arrows. Each certificate projects to a cone of the
given shape. The cones to be certified are terminal objects,
pullbacks and colimits of all small shapes. Write $\hh{A}{X}$ for
the bisimplicial set of array maps with parameters. Let $\pi$
be the identity on the horizontal simplex category and send each
certificate sort to $[0]$. With $\bo$ denoting external product,
\[
 A\odot L=A\times\pi^*L,\qquad
 \hh{A}{X}_{p,q}=\operatorname{Hom}_{\Raw}
       (A\odot(\Delta^p\bo\Delta^q),X).
\]
At certificate sort $a$ the parameter gives $M_aA\times L_{0,\bullet}$.
Thus a horizontal arrow requires certificates at its two ends
and can itself be noninvertible. A rule is a
monomorphism $r:A_r\into B_r$. An algebra chooses a section of
\[
 \hh{B_r}{X}\longrightarrow\hh{A_r}{X}
\]
as bisimplicial sets, for every generating rule and every listed
relative instance. We take the full list of \cite[Section~2]{II},
including both descent tests, $\cell{Cart}_K$ and $\cell{Ind}_K$
and their relative instances.
A strict algebra
map preserves every section. Write $F\dashv U_{\rm a}$ for the
free-forgetful adjunction and $T=U_{\rm a}F$ for the term monad
\cite[Proposition~3.1 and Theorem~3.2]{II}.

\begin{proposition}\label{arraycomp}
With equivalences detected on context categories, the ordinary
relative category $\Str$ of all strict algebras presents $\Log$.
For every $\V$-small ordinary category $J$, localization of
$\Str^J$ at pointwise weak equivalences gives $\Fun(NJ,\Log)$.
\end{proposition}
\begin{proof}
Give the $\V$-small raw arrays the injective model structure
and localize at the generating rules before adjoining their
relative instances. Denote the result by $\B$. The sorts and
rules form $\V$-small sets, and the injective structure is left
proper and simplicial, with all objects cofibrant
\cite[Propositions~A.2.8.2 and A.3.7.3]{HTT}. Its simplicial
mapping space is the vertical space $\hh{A}{X}_{0,\bullet}$.

By \cite[Lemmas~4.1--4.3]{II} the fibrant objects of $\B$ are
exactly the local arrays. Injective fibrancy means Reedy fibrancy
of the simplicial space and Kan fibrations on the certificate
projections. One lifts on the simplicial space and then on each
certificate sort. The monic rules give Kan fibrations on vertical
mapping spaces. Locality requires them to be trivial. By the recognition
test, this means that the space is complete Segal, the specified
universal cones exist with contractible certificate fibers and
only these cones are certified, and descent holds. The horizontal
power test then gives the relative instances.

Every algebra has local underlying array \cite[Lemma~4.2]{II}.
Indeed for each $r$ its relative operations against vertical
boundaries supply, by adjunction, fillers against every
$\partial\Delt q\into\Delt q$ in the vertical restriction map,
including $q=0$.

Between local arrays the vertical mapping space is the core of
the geometric functor category \cite[Proposition~4.4]{II}.
Forgetting certificates retains the components preserving the
marked cones. Their lifts have contractible fibers by the trivial
Kan fibrations onto the valid components. Forgetting respects
composition. To mark a logos, take a $\V$-small complete Segal
presentation and include the full union of valid components at
each certificate sort. Thus $\B$
presents $\Log$ \cite[Theorem~1.3.4.20]{HA}. Weak equivalences
between local arrays are exactly the context equivalences.

For every array $P$ the unit $\eta_P:P\into TP$ is a trivial
cofibration in $\B$. It is monic by \cite[Proposition~3.1]{II}.
Relative initiality \cite[Theorem~5.1]{II} at horizontal level zero
gives a weak equivalence on vertical mapping spaces into every
local array. Since $TP=U_{\rm a}FP$ is local, naturality of $\eta$
and two out of three show that $F$ preserves weak equivalences. The
forgetful functor preserves and detects them on algebras.

For any strict algebra $A$ the triangle identity
\begin{equation}\label{triangle}
 U_{\rm a}\epsilon_A\,\eta_{U_{\rm a}A}=\id_{U_{\rm a}A}
\end{equation}
now makes the strict counit $\epsilon_A:FU_{\rm a}A\to A$ a weak
equivalence. Unit and counit thus exhibit inverse equivalences
after localization.

On strict $J$-diagrams the unit and counit work objectwise.
In particular they give inverse homotopies on classifying spaces
of weak equivalences after composing the two functors in either
order. The injective structure on $\B^J$ has every diagram
cofibrant. Rectification \cite[Proposition~1.3.4.25]{HA} identifies
its localization with $\Fun(NJ,\Log)$.

For the comparison before completion, apply the test of
Section~\ref{test} to the localization functor of $\B$.
Rectification for $J$ gives realization. For two strict diagrams
$X,Y$ replace $Y$ by an injectively fibrant diagram $Y'$ along a
trivial cofibration. Given an equivalence from $X$ to $Y$ in the
functor category, its composite to $Y'$ is represented by a map
$X\to Y'$ since $X$ is cofibrant. This map is a weak equivalence,
so $X\to Y'\leftarrow Y$ represents the prescribed path class.
The argument applies also to every product of $J$ with a finite
poset. This proves the space comparison for arrays, hence for
strict algebras via the forgetful functor. On local arrays this
is the indicated context comparison since forgetting certificates
respects composition and presents the equivalence from the
localization of $\B$ to $\Log$.
\end{proof}

Together with Section~\ref{size} this proves Theorem~\ref{main}.

\paragraph{Fewer chosen sections.}
One may omit $\cell{Cart}_K$ and $\cell{Ind}_K$ with their
relative instances. Denote the resulting term monad by $T_-$.
The remaining tests already force locality, and the two omitted
rules hold on every local array \cite[Lemmas~4.2--4.3]{II}.
For clarity, relative initiality still holds in all horizontal
degrees. The construction of \cite[Proposition~3.1]{II} applies
to the smaller list of monomorphisms. Every attaching map is a
coproduct of pushout products of retained rules with inclusions
of parameter objects. Mapping into a local array takes each step
to a trivial Reedy fibration by \cite[Lemma~4.3]{II}. For a fixed
parameter inclusion, extend a lift at each successor stage and
take the compatible union at each limit stage. This gives the
lifting property of \cite[Theorem~5.1]{II} for the reduced unit.

By freeness the underlying map $T_-P\to TP$ into the full free
algebra with the extra sections forgotten commutes with the
units. Both units are weak equivalences in $\B$. Thus the
classifiers agree up to equivalence under $P$. The proof of
Proposition~\ref{arraycomp} applies to the reduced list, so the
forgetful functor between the two categories of strict algebras
induces an equivalence after localization by comparison with
$\B$. We have used no equality of their chosen sections.

\section{Models and Morita equivalence}\label{last}

\subsection{Coherent families and descent}

In the canonical coherent model of a logos $E$ the families form
the codomain fibration $E^{[1]}\to E$ and terms are sections. For
$D:K\to E$, gluing takes $Y\to D$ to $\colim Y\to\colim D$.
It is left adjoint to restriction, since maps out of $\colim Y$
over $\colim D$ are compatible maps from the $Y_k$ to the
pullbacks. Restriction lands in cartesian families, on which
gluing inverts it by \eqref{vk}.

We define the $\oo$-category of coherent models
$\Mod_{\rm coh}(\mathrm{GHoTT}_\kappa)$ in stages. The initial
data are a logos $E$, a cartesian fibration $\mathcal F\to E$
and a cartesian equivalence $c:\mathcal F\simeq E^{[1]}$ over
$E$ given by comprehension. A map over a geometric functor $f:E\to B$ is
a functor on families preserving cartesian edges, equipped with an identification on
comprehensions. We retain equivalences of all these data.
Composition pastes the identifications. For comprehension equivalences
$c:\mathcal F\simeq E^{[1]}$ and $d:\mathcal G\simeq B^{[1]}$
the space of lifts over a geometric functor $f:E\to B$ is the
homotopy fiber at $f^{[1]}c$ of
\[
 \Fun^{\rm cart}_{/E}(\mathcal F,f^*\mathcal G)\core
 \longrightarrow
 \Fun^{\rm cart}_{/E}(\mathcal F,f^*B^{[1]})\core .
\]
The point includes the map to $E$. It is cartesian because $f$
preserves pullbacks. Postcomposition with $f^*d$ is an equivalence,
so this fiber is contractible.

More precisely, over an $r$-simplex $E_\bullet:[r]\to\Log$
take the space of equivalences to the codomain diagram
$E_\bullet^{[1]}\to E_\bullet$ in
$\Fun([r],\Cat_\oo)_{/E_\bullet}$, with variable source.
This space is contractible since the identity is terminal among
equivalences to a fixed target. We use cartesian fibrations as
representatives. The transitions preserve cartesian edges because
geometric functors preserve pullbacks. Restriction of diagrams
defines the face and degeneracy maps.

Transport the inputs along comprehension. For each $K$ let
$I_K(E)$ be the Grothendieck construction of
\[
 E^\op\longrightarrow\Spc,\qquad x\longmapsto\Fun(K,E_{/x})\core .
\]
For $u:y\to x$ the transport goes from $(x,D)$ to $(y,u^*D)$.
An arrow consists of a change of base and an equivalence with the
reindexed diagram. Let $O_K(E)$ be the construction with a
colimit cocone adjoined. It is functorial since pullback preserves
colimits. The choice of colimits is a coherent section of
$O_K(E)\to I_K(E)$. This projection is an equivalence of left
fibrations over $E^\op$, by the contractibility of the space of
colimit cocones on each diagram. Its section space over $I_K(E)$
is therefore contractible.

For gluing use the core of the arrow category of diagrams in
each slice. Adjoin a colimit in the arrow category and identify
its target cocone with the one already chosen. Colimits are
pointwise, so both choices and the space of identifications are
contractible. For the finite constructors the output consists
of a target and an equivalence from the specified total object
in the appropriate slice, over the pair context for the diagonal.
These choices are again contractible and stable under pullback.

For dependent extension adjoin a motive, local solution,
boundary section and a homotopy witnessing their agreement on
the boundary. Use pullback and equivalence as before. Write $S$ for the space of sections over
the colimit and $T$ for that of compatible local sections. Restriction
$S\to T$ is an equivalence by the universal property in the slice.
For the finite constructors use restriction along the given
equivalence of total objects, with the same conclusion. For
every $m$ we obtain a natural equivalence
\[
 S^{\Delt m}\longrightarrow
 T^{\Delt m}\times^h_{T^{\partial\Delt m}}S^{\partial\Delt m}.
\]
For each rule, including extension for gluing when present,
take the diagram on this enlarged input category assigning to
an input the homotopy fiber of the displayed map there. Pullback
of sections and transport along input equivalences define its
action on arrows. A coherent choice is a point of its limit.
This diagram is equivalent to the terminal diagram, hence the
limit is contractible.

To specify maps and composition at once, take a simplex
$E_\bullet:[r]\to\Log$ with family data as above. Denote the
input category of a rule by $I(E)$, with the choices at earlier
stages fixed. Geometric functors act on these inputs since they
preserve pullbacks and colimits. On the total category
\[
                 \int_{[r]} I(E_j)
\]
use the space-valued functor assigning to each input its space
of outputs. In a fiber it acts by substitution and equivalence.
Along a transition it sends an output to its geometric image,
using the earlier comparisons to identify the inputs. These
actions commute coherently by the universal properties of
pullbacks and colimits. For extensions the functor is obtained
by taking the indicated homotopy fibers of spaces of sections.

The additional datum on the simplex is a point of the
limit of this functor. For $r=1$ this includes the identification
of the image choice with the target choice on image inputs.
Restriction along maps of ordinals defines the simplicial structure
by functoriality of the total categories and restriction of
sections. The output functor is pointwise contractible, so each
such limit is contractible. Taking all rules in order gives a
levelwise equivalence to the nerve of the family data and hence
to the complete Segal nerve of $\Log$.

Writing $\Mod_{\rm strict}^{\Delta}(\mathrm{GHoTT}_\kappa)=\Spl$,
we obtain by Theorem~\ref{main}
\[
 \Mod_{\rm strict}^{\Delta}(\mathrm{GHoTT}_\kappa)[W^{-1}]
           \ \simeq\ \Mod_{\rm coh}(\mathrm{GHoTT}_\kappa).
\]
This comparison passes through $\Log$. It does not assign
coherent operations to individual high-degree choices on a
fixed carrier.

\subsection{Noninvertible transformations}

To recover the full category of geometric functors, use the
powers $E^{[m]}=\Fun([m],E)$. Each is a logos. Limits and
colimits are computed pointwise, and so is descent by the
cartesian prism criterion \cite[Lemma~2.1]{I}. A functor to
$E^{[m]}$ is geometric precisely when each evaluation is geometric.
Currying therefore gives
\[
 \Map_{\Log}(A,E^{[m]})\simeq
        \Fun([m],\Fun_{\geo}(A,E))\core.
\]
As in \cite[Section~7.4]{I}, the complete Segal nerve satisfies
\begin{equation}\label{powers}
 \big([m]\longmapsto\Map_{\Log}(A,E^{[m]})\big)
      \ \simeq\ N_{\rm R}\Fun_{\geo}(A,E).
\end{equation}
For $f:A\to B^{[m]}$ and $g:B\to E^{[m]}$, the composite at this
level is
\[
 A\xrightarrow{f} B^{[m]}\xrightarrow{g^{[m]}}
 E^{[m]\times[m]}\xrightarrow{\Delta^*}E^{[m]}.
\]
The diagonals are natural in $[m]$. Their iterates give the
associativity coherences, and the constant diagrams give the units.

Apply \eqref{strong} to $I=\Delta^\op$. There is a single
simplicial object in split models realizing $[m]\mapsto E^{[m]}$,
with all face and degeneracy identities strict. The space of
realizations with a specified semantic identification is contractible
in the sense of Section~\ref{size}. This does not specify powers
on a given split carrier. For arrays one can exponentiate the
sections before localization \cite[proofs of Theorem~3.2 and Lemma~4.3]{II}.
Indeed $\hh{A}{X^L}\cong\hh{A}{X}^L$, so horizontal powers present
the corresponding functor categories. Formula \eqref{powers} uses
these powers and makes no claim about raw transformations of split
models.

\subsection{Models under a presentation}

Let $P$ be a raw array, and write $S=\Syn(P)$ for the logos of the
local array $TP$. On the algebra side the strict undercategory
$FP/\Str$ is related to $P/\B$ by the induced adjunction. The
right adjoint sends $a:FP\to A$ to $U_{\rm a}(a)\eta_P$. The
unit and counit on codomains are the weak equivalences of
Proposition~\ref{arraycomp}.

We verify that $P/\B$ presents $\Log_{S/}$. Pushout along
$\eta_P:P\into TP$ and restriction back are inverse after
localization. Indeed the map from any original target to its
pushout is a trivial cofibration. For an object under $TP$ the
counit retracts this map, hence is a weak equivalence as well.
Now $TP$ is cofibrant and fibrant. First replace an arbitrary codomain by a fibrant one, then factor
the resulting arrow to
represent objects by cofibrations $u:TP\into X$ with fibrant
target. Given another such object $v:TP\into Y$, the strict
mapping space under $TP$ is the fiber at $v$ of
\[
 \Map_\B(X,Y)\longrightarrow\Map_\B(TP,Y).
\]
This is a Kan fibration, so the fiber computes the derived mapping
space. The comparison sends a strict commuting triangle to the
triangle with constant comparison homotopy. On mapping spaces
this is precisely the map from the strict to the homotopy fiber.
These representatives cover all arrows with source $S$,
which proves the assertion.

For $\Spl$, choose a split realization of $S$ with an identification
and form the derived undercategory. Equivalently take the fiber
in $\Cat_\oo$ of source evaluation on the localized arrow category.
Theorem~\ref{main} for $I=[1]$ identifies this with the same
$\Log_{S/}$. Here the fiber is taken after localization.

To compare presentations let $A_P$ be the category presented by
a complete Segal replacement of the underlying simplicial space of
$P$. Each certificate vertex determines a cone or cocone in $A_P$.
Write $\Mod_P(E)$ for the full subcategory of $\Fun(A_P,E)$ on
functors carrying these diagrams to universal cones or cocones of
the indicated kind \cite[Proposition~4.4]{II}. A geometric functor
acts on $\Mod_P$ by postcomposition.

Target evaluation on $\Log_{S/}$ is the left fibration classified
by $\Map_{\Log}(S,-)$. Its fiber at $E$ is a space.
In fact, by relative initiality,
\[
  \Log_{S/}\times_{\Log}\{E\}\simeq
  \Map_{\Log}(S,E)\simeq\Mod_P(E)\core .
\]
Evaluating also at $E^{[m]}$ recovers the noninvertible maps
by \eqref{powers}. For instance, for one unmarked generator in
spaces the map $\varnothing\to *$ is a model morphism invisible
in the core.

Maruyama \cite[Corollary~46]{Mar} gives a Morita correspondence
for Grothendieck classifiers using coherent interpretations and
pseudonaturality. Here naturality means coherent naturality on
all of $\Log$ along geometric functors. We can also test the
equivalence by a single strict map of free algebras.

\begin{corollary}[Morita equivalence]\label{morita}
For raw arrays $P,Q$ the following conditions are equivalent.
\begin{enumerate}
\item Their category-valued functors of models on $\Log$ are
naturally equivalent.
\item Their space-valued functors of models obtained by taking
cores are naturally equivalent.
\item $\Syn(P)$ and $\Syn(Q)$ are equivalent as logoi.
\item Split realizations of the two classifiers are equivalent in
$\Spl[W^{-1}]$.
\item There is a strict algebra map $FP\to FQ$ which is a weak
equivalence.
\end{enumerate}
\end{corollary}
\begin{proof}
By relative initiality \cite[Theorem~5.1]{II} we have
\[
 \Mod_P(E)\simeq\Fun_{\geo}(\Syn(P),E)
\]
naturally in $E$. Indeed the comparison is precomposition by
the fixed generator map $A_P\to\Syn(P)$, which commutes with
postcomposition by geometric functors, including their coherences.
Taking cores gives (2) from (1). These cores
are represented by the classifiers, so Yoneda gives (3) from (2).
Precomposition with an equivalence gives (1) from (3).
Conditions (3) and (4) are equivalent by \eqref{comparison},
and forgetting the sections gives (3) from (5).

For (3) to imply (5), choose an equivalence of the classifiers.
By \cite[Theorem~3.2 and Corollary~5.2]{II} the map
\[
  \hh{FP}{FQ}_{\rm alg}\ \cong\ \hh{P}{TQ}\
     \longrightarrow\ \hh{TP}{TQ}
\]
given by free extension is a levelwise weak equivalence.
Indeed it is a section of the trivial Reedy fibration given by
restriction along $\eta_P$. At horizontal degree zero the target
is the mapping space between the local arrays. Hence the component
of our equivalence contains a strict algebra map, which is a weak
equivalence by detection. This argument uses freeness of the
source. It gives no strictly inverse pair on the chosen carriers.
\end{proof}

For example, let $\hsh C$ be the horizontal array of a $\V$-small
quasicategory $C$ with no certificates. Its models in $E$ are all
functors $C\to E$. With $L$ the free finite-limit completion and
$P_s$ the free small-colimit completion, we have equivalences under $C$
\[
 \Syn(\hsh C)\simeq P_sLC\simeq P_sQ_\omega C .
\]
The first follows by the free logos calculation in
\cite[Proposition~7.1]{I} and \cite[Section~2.3]{III}. In the second,
$Q_\omega$ adjoins limits of compact weight for the enrichment
in spaces \cite[Section~5]{IIIb}. These give the same split
classifier up to localization. The comparison is made after
cocompletion, without identifying $LC$ with $Q_\omega C$.

\subsection{The path in a pushout}

Return to the span $B\leftarrow A\to C$ and a motive $M$ over
its pushout. Write $M_A,M_B,M_C$ for the restrictions. In derived
section spaces the target of the computation rule is
\[
 \Sec(B,M_B)\times^h_{\Sec(A,M_A)}\Sec(C,M_C).
\]
For the identity span on a point and fiber $S^1$ the homotopy
fiber of the projection to the two outer values at $(1,1)$ is
$\Omega_1 S^1\simeq\mathbb Z$. The pushout itself is contractible.
Fixing the outer values is what makes the winding number visible.

For the two-edge weight computed in \cite[Section~9]{II}, a lift gives a value on $A$ and homotopies
from that value to the two restrictions. Together they specify the
path in the homotopy pullback. In \eqref{squareind} at $m=0$ the
map on $H_D$ includes both homotopies. The diagonal agrees with it
on the entire weight, so the two projections preserve the chosen
path data themselves. At $m=1$ the same square fixes the two ends
of a homotopy of extensions.

To keep these paths, \eqref{namespresheaf} uses substitution by
every simplex of a probe map and \eqref{frame} makes the term tests
fibrations. A strict map given only in degree zero supplies no such
action. Our comparison requires strict maps in all parameter
degrees and allows changes of presentation by weak equivalences.

\small\linespread{0.96}\selectfont

\end{document}